\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.05in,headheight=14pt,headsep=16pt,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,enumitem,booktabs}
\usepackage{microtype,fancyhdr,tikz}
\usepackage[font=small,labelfont=bf,labelsep=quad]{caption}
\usepackage{hyperref}
\input{glyphtounicode}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{hatwide}{02C6}
\pdfglyphtounicode{tildewide}{02DC}
\pdfglyphtounicode{radicalbig}{221A}
\let\originalmapsto\mapsto
\let\originalne\ne
\newcommand{\compositerelation}[2]{\mathrel{%
  \pdfliteral direct {/Span <</ActualText <FEFF#1>>> BDC}%
  #2\pdfliteral direct {EMC}}}
\renewcommand{\mapsto}{\compositerelation{21A6}{\originalmapsto}}
\renewcommand{\ne}{\compositerelation{2260}{\originalne}}
\definecolor{deep}{HTML}{143D57}
\definecolor{sea}{HTML}{086764}
\definecolor{rust}{HTML}{984328}
\newcommand{\PaperTitle}{Maxwell recovery from a boundary patch at one frequency}
\newcommand{\PaperAuthor}{Mark Gladden - Astra 6.3}
\newcommand{\PaperKeys}{Maxwell equations, inverse boundary problems, local Cauchy data, anisotropic media, unique continuation, exponential instability}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},pdfkeywords={\PaperKeys},
 pdfsubject={Inverse problems for Maxwell equations on smooth three-manifolds},
 colorlinks=true,linkcolor=deep,citecolor=sea,urlcolor=sea,bookmarksnumbered=true,
 pdfdisplaydoctitle=true}
\setlist{nosep,leftmargin=1.9em,topsep=.35em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\cC}{\mathcal C}
\newcommand{\cP}{\mathcal P}
\newcommand{\cD}{\mathcal D}
\newcommand{\cI}{\mathcal I}
\newcommand{\cN}{\mathcal N}
\newcommand{\cF}{\mathcal F}
\newcommand{\cT}{\mathcal T}
\newcommand{\cR}{\mathcal R}
\newcommand{\dd}{\mathrm d}
\newcommand{\trc}{\mathrm t}
\newcommand{\T}{\mathsf T}
\newcommand{\starG}{{*}_g}
\newcommand{\eps}{\varepsilon}
\newcommand{\tf}{\mathrm{tf}}
\newcommand{\ctr}{\mathrm{tr}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\phys}{\mathrm{phys}}

\DeclareMathOperator{\curl}{curl}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\sym}{sym}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{\PaperTitle}{title}
\begin{center}
{\LARGE\bfseries\color{deep}Maxwell recovery from a boundary patch\\[3pt] at one frequency\par}
\vspace{10pt}
{\large \PaperAuthor\par}
\vspace{2pt}
EQP.ai research laboratory
\end{center}
\begin{abstract}
At one known frequency, prescribe the tangential electric field on an open boundary patch, set it to zero elsewhere and record the tangential magnetic field on the patch. We use the full relation of labeled, calibrated complex traces, including all outputs at resonance. We prove that one-sided inclusion of these relations suffices to identify smooth compact connected oriented three-manifolds and their Maxwell coefficients up to an orientation-preserving diffeomorphism. For two given systems the map extending the prescribed orientation-preserving patch identification is unique. The coefficients consist of a common real positive definite spatial tensor and a complex two-by-two matrix with upper right entry one and nowhere vanishing determinant. For positive scalar permeability and permittivity and nonnegative conductivity on Euclidean bodies sharing a measured disk on the same side, we recover the domain and the three coefficients in physical coordinates. The proof continues a kernel satisfying both physical curl systems. Cancellation on a shell controls the singular inverse before the metrics agree. We identify the remaining first derivative in a comparison of fields as an infinitesimal change of coordinates. Opposite real permittivity perturbations in a dissipative ball give exponentially close responses even on the full boundary.
\end{abstract}
\noindent{\small\textbf{Keywords}\quad\PaperKeys.\par}
\smallskip
\noindent{\small\textbf{MSC 2020}\quad 35R30 (primary), 35Q61, 35B60, 78A46.\par}

\section{The measurement and the result}\label{sec:data}
An experiment on a disk can use many spatial patterns at the same temporal frequency. The question is whether the entire response on that disk distinguishes smooth media even when the shape of the rest of the body is unknown. There are two difficulties. Electric input controls only part of the boundary values of an elliptic enlargement. Moreover, the comparison of fields at two nearby points can imitate a change of material. We keep the first-order equations during continuation and determine exactly which part of this second effect can survive.

Let $X$ be a smooth compact connected oriented three-manifold with smooth nonempty boundary. A smooth Riemannian metric $g$ and a channel matrix $B$ specify the system
\begin{equation}\label{eq:system}
 U=\binom{E}{H},\qquad \dd U=\starG BU,\qquad
 B=\begin{pmatrix}a&1\\c&b\end{pmatrix},\qquad ab-c\ne0 .
\end{equation}
The fields are complex one-forms. The metric is real and positive definite. The functions $a,b,c$ are smooth and may be complex. The determinant condition is pointwise, including at the boundary. Smooth means $C^\infty$. The Hodge star acts on space and $B$ acts on the two labels. Identify a two-form in positive coordinates with the vector density of its $23,31,12$ components. Then
\begin{equation}\label{eq:N}
 L U=\curl U-NU,\qquad
 N=B\otimes C,\qquad C=\sqrt{\det g}\,g^{-1},\qquad
 \Div(NU)=0\quad\text{if }LU=0 .
\end{equation}
Here curl and divergence use coordinate derivatives in each channel. The spatial density $C$ is shared by every block. In particular $C=N_{12}$ and $g=(\det C)C^{-1}$.

Write $\trc$ for tangential pullback. For a nonempty relatively open $\Gamma\subset\partial X$ let $\widetilde f$ denote extension by zero from $\Gamma$ and set
\begin{equation}\label{eq:data}
 \cC_\Gamma(g,B)=
 \left\{(f,\trc H|_\Gamma)\ \Bigg|\
 \begin{aligned}
 &f\in C^\infty_c(\Gamma,T^*\Gamma\otimes\C),\\
 &LU=0,\quad \trc E=\widetilde f\ \text{on }\partial X
 \end{aligned}\right\}.
\end{equation}
We use smooth solutions, equivalently finite energy solutions with these inputs by Section~\ref{sec:boundary}. The two entries have fixed labels, phases and relative calibration. An arbitrary nonempty patch is allowed, with no hypothesis on the shape of the unmeasured boundary. We compare systems at the same known frequency, already incorporated in $B$. We impose no law for the frequency dependence of its entries. The support restriction applies only to the electric trace. All outputs for each admissible input are retained, including those for zero input. At a regular parameter (zero nullity for zero input) this is the graph of a local admittance map. The definition also records which input traces are possible at resonance.

\begin{theorem}[One patch]\label{th:main}
For two such systems let $\iota:\Gamma_1\to\Gamma_2$ be a specified smooth diffeomorphism preserving the induced boundary orientations. Pull back both traces by $\iota$. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\cC_{\Gamma_1}(g_1,B_1)\subseteq\iota^*\cC_{\Gamma_2}(g_2,B_2)$.
\item The two relations in \textup{(i)} are equal.
\item There exists a smooth orientation-preserving diffeomorphism $\Phi:X_1\to X_2$ such that
\begin{equation}\label{eq:gauge}
 \Phi|_{\Gamma_1}=\iota,\qquad \Phi^*g_2=g_1,\qquad B_2\circ\Phi=B_1 .
\end{equation}
\end{enumerate}
For the given systems and identification this diffeomorphism is unique. Neither the patch nor the boundary is required to be connected.
\end{theorem}

Pullback commutes with exterior differentiation and with the star for the pulled back metric and orientation. This proves (iii) implies (ii). An isometry fixed on a boundary disk fixes the inward unit normal and the short normal geodesics there. It therefore fixes a collar and then the whole connected interior by continuation along geodesic segments. This proves the uniqueness assertion. We prove necessity in Sections~\ref{sec:boundary}--\ref{sec:jets}.

\subsection{Physical interpretation and examples}
In the convention $e^{-i\omega t}$ at known $\omega>0$, the ordinary Maxwell equations take the form \eqref{eq:system} when
\begin{equation}\label{eq:ordinary}
 H=i\omega H_{\phys},\quad C=\mu,\quad
 \epsilon+i\sigma/\omega=qC,\qquad a=b=0,\quad c=\omega^2q .
\end{equation}
Indeed the physical curls are $i\omega\mu H_{\phys}$ and $-i\omega(\epsilon+i\sigma/\omega)E$. For real permittivity and conductivity the real and imaginary parts of $cC/\omega^2$ give $\epsilon$ and $\sigma/\omega$. If the permittivity itself is freely complex, adding $iT$ to it and subtracting $\omega T$ from the conductivity leaves this combination unchanged for a real tensor $T$. Likewise, with only smoothness and positivity imposed, a small positive multiple of $(\omega'-\omega)^2 C$ added to the permittivity at frequency $\omega'$ is invisible at $\omega$. An unknown constant magnetic gain would allow $\mu\mapsto t\mu$, $(\epsilon,\sigma)\mapsto(\epsilon,\sigma)/t$, $H_{\phys}\mapsto H_{\phys}/t$ for $t>0$. The calibration excludes this change.

\begin{cor}[Euclidean bodies]\label{cor:euclidean}
Consider closures of smooth bounded connected domains in $\R^3$ sharing a measured open disk on the same side, with identity identification there. Suppose that $\mu,\epsilon>0$ and $\sigma\ge0$ are smooth real scalar functions, acting by multiples of the identity, in \eqref{eq:ordinary}. Inclusion of the disk relations at one known positive frequency forces equality of the domains and of all three functions in physical coordinates.
\end{cor}
In this formulation a hole has perfectly conducting walls with $\trc E=0$. The conclusion includes the walls. Contents beyond them do not enter the problem.
\begin{proof}
The metric is $\mu^2 I$, so $D\Phi^\T D\Phi=e^{2f}I$. The tangent action and orientation give $f=0$ and $D\Phi=I$ on the disk. The connection transformation gives
\[
 D^2\Phi(v,w)=D\Phi\big(v\,\dd f(w)+w\,\dd f(v)-(v\cdot w)\nabla f\big).
\]
Differentiating $D\Phi=I$ along a unit tangent and taking both arguments equal to it gives $\dd f=0$. Flatness of $e^{2f}I$ gives
$0=-D^2f+\dd f\otimes\dd f-(\Delta f+|\nabla f|^2)I$ by the conformal Ricci formula. Taking the trace yields $D^2f=\dd f\otimes\dd f-\frac12|\nabla f|^2I$. Along an inward segment and then any piecewise smooth interior path, uniqueness for this ordinary differential equation for $\nabla f$ gives $\nabla f=0$. Thus $D^2\Phi=0$ and $\Phi$ is the identity. Now use \eqref{eq:ordinary}.
\end{proof}

\begin{example}[An invisible shear]\label{ex:shear}
On the unit ball take $C=I$, $a=b=0$, $c=1$. Let $\chi$ be an interior bump equal to one near zero. The map $\Phi(x)=x+\tau\chi(x)x_2 e_1$ is a boundary-fixing diffeomorphism for sufficiently small $\tau$ by the Lipschitz bound on its perturbation of the identity. For $J=D\Phi$ the transformed density and field are
\[
 C'=(\det J)J^{-1}(C\circ\Phi)J^{-\T},\qquad
 U'=(I_2\otimes J^\T)(U\circ\Phi).
\]
The spatial entry $C'_{12}=-\tau$ near zero changes while even the full boundary relation stays fixed. Dropping $B_{12}=1$ would allow the additional ambiguity $C\mapsto fC$, $B\mapsto B/f$ for any smooth positive $f$, since $N$ would be unchanged.
\end{example}

Invertibility allows a Jordan block with $a=b\ne0$, $c=0$. At $a=b=c=0$ all compactly supported $(\dd u,0)$ lie in the zero-input kernel, defeating the finite-dimensional argument below. An unseen disconnected component could always carry the zero field. Our proof uses a common real spatial tensor both in the elliptic reduction and in the final algebra. It gives no result for unrelated anisotropies.

\subsection{Antecedents and the main step}
Full-data Euclidean uniqueness for scalar media goes back to Ola, P\"aiv\"arinta and Somersalo \cite{OPS}, with a $C^1$ result under first-order boundary agreement in \cite[Theorem 1.1]{CZ}. Joshi and McDowall \cite[Theorem B and Corollary C]{JM} treat smooth chiral media with full admittance data. Caro, Ola and Salo \cite[Theorems 1--2]{COS} use reflection for planar or spherical inaccessible parts with additional coefficient hypotheses and discuss restricted Cauchy data at resonance. Brown, Marletta and Reyes \cite[Theorem 1.1]{BMR} allow an arbitrary accessible part on a given domain with both differences supported in the interior. Equality of all jets on a disk cannot supply this collar assumption. Even $e^{-1/t^2}$ at positive depth $t$, cut off and extended by zero, is flat on the disk. Chung, Ola, Salo and Tzou \cite[Theorems 1.1--1.2]{COST} allow restricted observation, even on any open patch for a strictly convex Euclidean domain, with full boundary input and second-order boundary agreement.

For anisotropic Maxwell equations Kenig, Salo and Uhlmann \cite[Theorems 1.1--1.2]{KSU} use full admittance and admissible geometry, including a fixed admissible conformal background. Kurylev, Lassas and Somersalo \cite[Theorem 2.14]{KLS} recover geometry and scalar impedance from a sufficiently long local time response. Liu \cite[Theorem 1.2]{Liu} states a local geometric result under real analyticity. For boundary recovery see Holman and Torega \cite{HT} on anisotropies and Wu and Yang \cite[Theorem 1.1]{WY} on all scalar jets with an obstacle. For constant $a=b=0$, $c=\kappa^2\ne0$, the fields $H\pm\kappa E$ are curl eigenfields. The off-patch condition couples their traces. The normal-to-tangential data of the Beltrami problem in \cite{EV} are different.

Our proof builds on the smooth scalar and connection methods of \cite{scalar,connection}. We use the cross extension, strict product levels and fixed-separation construction of \cite[\S3]{connection}, also developed in \cite[Appendix A]{CFKU}. C\^arstea, Feizmohammadi, Krupchyk and Uhlmann \cite[Theorem 1.1 and \S\S3--7]{CFKU} treat local inclusion for the scalar magnetic Schr\"odinger operator on unknown geometry. We adapt their stopping argument for different metrics, estimates with a free inner boundary, choice of weights and moment method. The infinitesimal change of the metric density appears in \cite[(4.13)]{CFKU}. Matrix displacements and the conformal Killing equation occur already in \cite[\S6]{connection} and Goel \cite[\S6]{Goel}. These inverse theorems require different operators or boundary information. In flat constant coefficients every constant pair solves our second-order enlargement, whereas only the zero constant pair solves \eqref{eq:system}. At a regular parameter prescribing the electric trace already fixes the entire physical solution. We cannot prescribe six independent Dirichlet components for the enlargement.

The mixed elasticity and flow result of Gladden and Astra 6.3 \cite[Theorem A, \S\S3--6 and Appendices A--B]{GA} is a direct precedent on a known Euclidean domain. In particular its constrained jets, direct and transpose kernels, inverse identities retaining a diagonal distribution, frame subtraction and derivative fit in \cite[(5.3)--(5.10)]{GA} inform our construction. The ordinary part of its normalized kernel has a bound of order $D^{-2}$ at separation $D$, in addition to a pressure term on the diagonal. Its final argument eliminates the fitted derivatives in fixed coordinates.

Here the inverse of curl with a material term can have a longitudinal singularity of order $D^{-3}$. Comparing different metrics differentiates this twice. Squaring $D^{-5}$ and integrating from radius $r$ gives a loss of order $r^{-7}$ in three dimensions. Matching field values on the inner shell gives only a factor $r^{7/2}$, leaving no power to spare after squaring. Matching first derivatives as well gives $r^{9/2}$, at the price of a possible displacement of the geometry. The proof has three stages.
\begin{enumerate}
\item We turn the physical traces into paired fields and two actual inverses. Field ratios give coordinates near a putative end of the region already identified.
\item We continue a mixed kernel on a band, with quantitative bounds at fixed positive separation only. A shell estimate for two curl fields controls the difference from one actual inverse. This permits a fit through first derivatives with an error smaller than the coefficient differences at a stopping point.
\item We prove that the surviving first derivative on physical jets is the derivative of pullback by a single real vector field. The field ratios detect that vector field. Thus a region of agreement cannot end in the interior.
\end{enumerate}
Section~\ref{sec:short} gives a shorter proof of Corollary~\ref{cor:euclidean} in common coordinates. Section~\ref{sec:instability} examines instability and sampling.

\section{Physical boundary problems and jets}\label{sec:boundary}

Integrals in identities pair one-forms with two-forms bilinearly by the wedge product, with the same notation for coordinate contraction. Norms use Hermitian products. We use standard Sobolev density, trace and compactness results, interior elliptic regularity, and the spectral and Fredholm theory of Hilbert spaces. The open-set uniqueness used here is proved independently in Section~\ref{sec:cross}.

\subsection{The two realizations}
Write $H(\dd)$ for $L^2$ one-forms with distributional exterior derivative in $L^2$, with its graph norm. The closure $H_0(\dd)$ of compactly supported interior forms is the kernel of the weak tangential trace. Indeed Stokes defines this trace against smooth tests. If it vanishes, extension by zero through a flattened boundary has no surface derivative. Inward translations followed by mollification and a partition of unity give the asserted approximation. Translation of the evaluation point slightly into the interior followed by mollification also gives density of smooth forms up to the boundary in the maximal domain. The bilinear Green formula for smooth forms is
\begin{equation}\label{eq:stokes}
 \int_X V^\T LU-\int_X(L^\T V)^\T U
 =\int_{\partial X}\sum_{j=1}^2\trc U_j\wedge\trc V_j,\qquad
 L^\T=\curl-N^\T .
\end{equation}
The left side bounds the trace pairing by the product of graph norms and gives its continuous interpretation. The transpose of the zero-electric-input realization on $H_0(\dd)\oplus H(\dd)$ has domain $H(\dd)\oplus H_0(\dd)$. Its \emph{second} trace vanishes. The material matrix is transposed without conjugation. Indeed testing on compact interior fields first gives the maximal graph condition for $V$. Arbitrary smooth second traces of $U$ then force $\trc V_2=0$, and density gives the converse.

\begin{lemma}\label{lem:fred}
The zero-input operator into pairs of $L^2$ two-forms is Fredholm of index zero. Solutions with smooth loads and smooth prescribed trace are smooth for both realizations.
\end{lemma}
\begin{proof}
Use the star to identify the range with one-forms and swap output rows. The derivative part is self-adjoint since its off-diagonal entries, minimal and maximal $\starG\dd$, are adjoints. The closed gradient space
\[
 \mathcal G=\dd H^1_0(X)\oplus\dd H^1(X)
\]
lies in its kernel and reduces it. In the second slot potentials are taken modulo constants. On $\mathcal G^\perp$ both divergences vanish weakly and the second field has zero normal trace by testing against all $H^1$ potentials. The first field already has zero tangential trace.

We recall why the graph norm here controls $H^1$. For a one-form with $\dd u,\delta_g u\in L^2$ and either homogeneous trace condition, reflect in a boundary normal chart. Use negative pullback for zero tangential trace, ordinary pullback for zero normal trace, and the reflected metric. The tangential transmission for $\dd$ and normal transmission for $\delta$ both hold. The metric is Lipschitz. For frozen coefficients the symbols of exterior multiplication and contraction give the $H^1$ bound by Fourier transformation. Localize and absorb the small oscillation multiplying first derivatives. For weak forms first convolve the localized equations. The commutator with a Lipschitz coefficient times a derivative is bounded on $L^2$ uniformly in the smoothing radius, by moving the derivative to the convolution kernel and using the Lipschitz difference. Passing to the limit proves the estimate with an additional $L^2$ term. Thus the complementary graph domain embeds compactly. The restricted self-adjoint operator has compact resolvent and index zero, allowing harmonic fields.

Multiplications from this complementary graph domain are compact. On $\mathcal G$ compress the swapped material matrix with rows $(c,b)$ and $(a,1)$, writing $P_0,P_g$ for the two gradient projections. Elimination of the bottom identity gives on Dirichlet gradients
\[
 P_0(c-bP_g a)\dd u=\dd((c-ba)u)+K\dd u,\qquad u\in H^1_0(X)
\]
with $K$ compact. Indeed $a\,\dd u=\dd(au)-u\,\dd a$ and the undifferentiated potential is compact in $L^2$ by Rellich. Apply the same identity to $c-ba$. Multiplication by $c-ba$ is invertible on $H^1_0$. Modulo compact terms the full operator is block triangular with Fredholm diagonal blocks of index zero. The block out of gradients need only be bounded. In detail, take parametrices for the two diagonal blocks and place them on the diagonal of a triangular parametrix. Its other nonzero block is minus their product with the bounded block between them. Both errors are compact. Scaling that bounded block to zero now gives the index by continuity.

For $LU=f$ in form notation, $\delta_g(BU)=\starG\dd f$, since $\delta_g=-\starG\dd\starG$ on one-forms. Thus
\begin{equation}\label{eq:lift}
 \begin{aligned}
 \cP_{g,B}U&=\delta_g(\dd U-\starG BU)+\dd\big(B^{-1}\delta_g(BU)\big)\\
 &=\delta_g f+\dd(B^{-1}\starG\dd f).
 \end{aligned}
\end{equation}
The principal part is $-\Delta_g I_6$, where $\Delta_g=\Div_g\nabla_g$. This proves smooth interior regularity for distributional solutions with smooth loads. At the boundary use $E$ and $aE+H$. Their curls and divergences are controlled by $U$, smooth coefficients and the load with its derivative, by invertibility of $B$. The normal trace of the latter field times oriented area is $\dd_\partial\trc E-\trc f_1$ by the first equation in the weak trace identity. Lift these smooth traces and use the preceding $H^1$ estimate. In normal coordinates the homogeneous conditions set specified components to zero. Local tangential difference quotients preserve them. Commutators in curl and divergence use at most derivatives of the already controlled order, so the same estimate gains one derivative on each tangentially differentiated pair. Curl solves for normal derivatives of tangential components and divergence for the normal derivative of the normal component. Differentiating these formulas successively in the normal direction recovers the remaining derivatives at each order. For the transpose use $V_2,V_1+bV_2$ and $B^\T$. This proves the bootstrap.
\end{proof}

A field with both tangential traces zero on a disk extends by zero there as a solution of the homogeneous first-order system with smoothly extended coefficients. Equation~\eqref{eq:lift} and open-set uniqueness give zero throughout the interior. In particular, on \emph{every} disk the first traces of a basis of the zero-input transpose kernel are independent. Fredholm solvability after a smooth trace lift and \eqref{eq:stokes} therefore give exactly $n$ independent compatibility conditions on the electric inputs, where $n$ is the direct nullity. The wedge pairing against compactly supported forms detects all these conditions. The magnetic traces of the direct kernel are also independent, so the space of outputs over zero has dimension $n$.

Under inclusion, the two input domains give $n_1\ge n_2$ by codimension, while the zero fibers give $n_1\le n_2$. The domains agree, the zero fibers agree, and each nonempty fiber is a translate of the common zero fiber. Hence the relations coincide. This argument never selects a solution at resonance.

We will also correct approximate fields. Choose $n$ fixed smooth lifts with input supported in a prescribed disk whose residual pairings with the transpose kernel form an invertible matrix. For an approximate field with residual $f$ add a linear combination of those lifts with coefficients $O(\|f\|_2)$ to satisfy compatibility. Solve away the remaining residual with zero input on a kernel complement. The total graph error is $O(\|f\|_2)$. The reverse construction uses second traces for the transpose. Here and in the kernel argument below we use the closed-operator transpose in the $L^2$ pairing. The graph domain is dense, and a functional annihilating the range belongs to the transpose kernel by definition.

\subsection{Two independent leading amplitudes}
\begin{prop}\label{prop:jets}
In the respective inward boundary normal coordinates over an identified disk all jets of $g$ and $B$ coincide.
\end{prop}
\begin{proof}
For a direct field on side 1 and a transpose field on side 2 use inputs supported inside the disk in the first and second slots, respectively. Their mixed boundary pairing in \eqref{eq:stokes} depends only on traces on the disk. Replacing the two traces of the direct field there by matching traces on side 2 shows that the pairing is zero.

Use consistently oriented collar coordinates $(x',t)$ with $g_j=\dd t^2+h_j(t)$, $J_j=\sqrt{\det h_j}$. For a fixed nonzero real tangential covector $\xi$ put $\rho_j(x')=|\xi|_{h_j(0)}$ and $z=\tau t$. The parameter $\tau\to\infty$ is a spatial oscillation. Construct layers on the two sides with respective signs $+,-$ and leading fields
\begin{equation}\label{eq:layer}
 e^{\pm i\tau x'\cdot\xi-\rho_j z}\chi_j(x')p_j\otimes(\pm i\xi-\rho_j\dd t),
 \qquad p_j\in\C^2 ,
\end{equation}
where both $\chi_j$ are smooth disk cutoffs. The two vectors $p_j$ are arbitrary. We construct the full layers first and take their input traces afterwards.

Here are details of this freedom. Use the direct or transposed material in each equation. After removing the tangential oscillation, the scaled differential is
$D_\tau=D+\tau^{-1}\dd'$ with $D=\pm i\xi\wedge+\dd t\wedge\partial_z$. Expand the amplitudes in powers of $\tau^{-1}$ with coefficients polynomial in $z$ times the decaying exponential, Taylor expanding the material and star at $t=0$. Solve simultaneously the scaled curl and closedness equations
\[
 D_\tau U-\tau^{-1}\starG BU=0,\qquad D_\tau(\starG BU)=0 .
\]
The leading term solves both frozen equations by $|\xi|_{h_j(0)}^2=\rho_j^2$. At each new order the right side of the $D$ curl equation is $D$-closed. Applying $D_\tau$ to the first residual gives $-\tau^{-1}$ times the second residual, already zero at the preceding order. Contraction with a tangential $v$ satisfying $\pm i\xi(v)=1$ solves that curl equation since $D\iota_v+\iota_vD=I$. Adding $D\phi$ preserves it. In the second equation this addition acts, after inverting the frozen channel matrix and taking the volume coefficient, by
$J_j(0)(\partial_z^2-\rho_j^2)\phi$. On the exponential times polynomials this is onto, since $\partial_z^2-2\rho_j\partial_z$ is onto on polynomials. For polynomial data, solve for the polynomial $\partial_z q$ by descending degree in $(\partial_z^2-2\rho_j\partial_z)q=p$ and choose $q(0)=0$. Since $\rho_j>0$ on the support, this uses only pointwise operations on the tangential coefficients and preserves their support. There is no prescribed higher trace at this stage. In particular the prescribed slot may start one order later than the other.

Truncation through order $M$ leaves scaled errors bounded by $C_M\tau^{-M-1}(1+z)^{k_M}e^{-c z}$ in a fixed collar, by Taylor's formula and $\inf\rho_j>0$ on the support. A fixed depth cutoff adds exponentially small errors. Hence the unscaled curl residual can be made $O(\tau^{-K})$ in $L^2$ for any prescribed $K$. Correct to exact fields as above, allowing the input to change inside the disk. To compare the exact and approximate pairings, localize both fields by a common chart cutoff equal to one on all input supports, including those of the fixed lifts. Identify collars and apply the graph bound of \eqref{eq:stokes} there, also to the product of the corrections. The approximate graph norms grow at most polynomially. Stokes for the two approximants in the same chart now gives, to any prescribed inverse power by increasing $M$,
\[
 \int V^\T(N_1-N_2)U\,\dd x=O(\tau^{-K}).
\]

All constants here may depend on the fixed cutoffs and the chosen order. Concretely, the mixed Stokes formula for the approximate fields gives the integral with $N_1-N_2$ plus the pairings of their two residuals, with opposite signs. The localized boundary integral differs from zero by the graph errors just estimated. Thus there is no differentiation of an uncontrolled trace.

Multiply by $\tau$ and integrate in $z$. For $C_j$ the leading contraction and integral are
$J_j(\rho_j^2+\rho_1\rho_2)/(\rho_1+\rho_2)=J_j\rho_j$, evaluated at the boundary. Localization and the arbitrary $p_j$ yield
\[
 B_1J_1\rho_1=B_2J_2\rho_2 .
\]
The $12$ entry squared in each direction determines $(\det h)h^{-1}$, hence $h$ since the tangential dimension is two. The other entries recover $B$.

Suppose the normal derivatives of orders below $l\ge1$ agree on the disk. Multiply the integral by $\tau^{l+1}$. Only the first possible difference times the leading fields remains, with common positive moment $\int_0^\infty z^l e^{-2\rho z}\,\dd z/l!$. In an orthonormal tangential frame put $K_l=\partial_t^l(h_1-h_2)$. The difference for $C$ at order $l$ is $\frac12(\tr K_l)I_3-\operatorname{diag}(K_l,0)$. Thus
\[
 2|\xi|^2\partial_t^l(B_1-B_2)
   +B\big(|\xi|^2\tr K_l-K_l(\xi,\xi)\big)=0.
\]
Entry $12$ gives $K_l=(\tr K_l)I_2$. Taking the trace gives $K_l=0$, then the channel derivatives agree. Induction and tangential differentiation finish the proof.
\end{proof}

\section{Pairing interior fields}\label{sec:global}

\subsection{A common exterior and two-sided inverses}
Extend the first system smoothly outwards over a disk compactly inside the patch and use that extension on the other side. Proposition~\ref{prop:jets} gives a smooth join. Keep the entry $12$ fixed and take the collar sufficiently thin to retain metric positivity and channel invertibility. Enlarge each manifold by the same graph $t=-b_0(x')$ with a smooth nonnegative height whose positivity set is a smaller disk, called the opening, with closure inside the patch. Several disjoint openings are allowed. Denote the enlarged bodies by $\widehat X_j$, the added open regions together by $E_0$, and choose a small closed coordinate ball $K$ strictly inside the first added region.

One smoothing operator $R_c$ with smooth finite-rank kernel supported compactly in $K^\circ\times K^\circ$ makes both enlarged zero-input problems invertible. Indeed the two nullspaces, direct and transpose, of each uncorrected problem restrict injectively to $K^\circ$ by open-set uniqueness. Choose smooth compact tests there giving dual coordinates on the first and smooth compact loads pairing invertibly with the second. The resulting finite-rank operator induces an isomorphism from kernel to cokernel. In the span of the two constructions the product of the corresponding determinants is a nonzero polynomial, with empty determinants one. Choose a simultaneous nonzero value. A sufficiently small nonzero multiple works since the complementary block remains invertible and the Schur block on each kernel has invertible linear term. Fix
\[
 G_j=(L_j+R_c)^{-1}
\]
on the enlarged bodies. These operators and their transposes are bounded from $L^2$ into their respective graph domains. For the transposes this follows first in $L^2$ by duality and then in the graph norm by the equation. They take smooth loads to smooth fields by Lemma~\ref{lem:fred} and smoothing. We also use $G_j$ for their distribution kernels, output argument first.

For any smooth compact load in $E_0$, restrict the first solution to the old body. Its electric trace is smooth with support in the closure of the openings. Replace this interior by a matching solution in the second old body, retaining the entire exterior. Both tangential jumps at each opening vanish. To check the weak equation at the rim, integrate in the graph slab $-b_0(x')<t<0$ against smooth test forms. The fundamental theorem in $t$ and differentiation of the lower limit in $x'$ give precisely the two graph Stokes terms. Where $b_0=0$ the limits coincide and $\dd b_0=0$, hence there is no rim term. The interface contributions cancel against the replacement, and the outer electric trace is zero. The correction acts solely on unchanged fields. Uniqueness for the corrected problem therefore gives
\begin{equation}\label{eq:exterior}
 G_1=G_2\quad\text{as distributions on }E_0\times E_0,
\end{equation}
including the diagonal. Thus the exterior loads used below are justified by the original boundary data. A \emph{paired field} will mean
\begin{equation}\label{eq:pairs}
 U_j=G_j f,\qquad f\in C^\infty_c(K^\circ;\Lambda^2\otimes\C^2)
\end{equation}
with the same load on both sides.

\subsection{Physical jets}
Partial boundary Runge approximation for Maxwell fields has been proved in other settings by Harrach, Lin and Liu \cite[Theorem 4.1]{HLL} and quantitatively by Pohjola \cite[Theorem 1.1]{Poh}. We need a finite-dimensional consequence for the corrected inverse with interior loads, including at an original resonance. The following argument also identifies which derivatives can be prescribed.
\begin{lemma}\label{lem:span}
On either side, at any finite list of distinct interior points outside $K$, the jets of \eqref{eq:pairs} through order $k=0,1,2$ fill independently the spaces defined by $LU=0$ and $\Div(NU)=0$ through order $k-1$. For $k=0$ there are no constraints. The complex dimensions at one point are $6,16,30$, respectively.
\end{lemma}
\begin{proof}
Let $T$ be an annihilator represented by a distribution of order at most $k$ at those points. Define $Z=G^\T T$ on interior tests by duality. This is a distribution by the local estimates from \eqref{eq:lift} and bounded inversion. It vanishes inside $K$ by the annihilation assumption. Thus $R_c^\T Z=0$ and testing $G(L+R_c)$ on compact fields gives $L^\T Z=T$. The interior remains connected on deleting finitely many points. Open-set uniqueness away from them implies that $Z$ is supported on the points.

At one point write the highest delta derivatives of order $l$ as a homogeneous polynomial symbol. If $l\ge k$, the term of degree $l+1$ in the curl vanishes. In each channel the top polynomial is $\xi p(\xi)$, since the relations $\xi_i v_j=\xi_j v_i$ imply divisibility by the respective coordinates. For $l=0$ this forces zero. For $l>k$, taking divergence of the equation gives at degree $l+1$ the vanishing of
$(\xi^\T C\xi)B^\T p(\xi)$, impossible for a nonzero top term. At $l=k>0$ subtract the full gradient of an order $k-1$ point distribution realizing this symbol. Its image under $L^\T$ tests precisely $\Div(NU)$ through order $k-1$. The remainder before applying $L^\T$ has order at most $k-1$ and tests only the differentiated first-order equations. Hence every annihilator is generated by the stated constraints.

With lower jets zero in an orthonormal frame, curl gives full symmetry and divergence after channel inversion gives zero trace. The increments in orders one and two are pairs of symmetric trace-free tensors of ranks two and three, of dimensions $2\cdot5$ and $2\cdot7$. Each attainable lower jet extends by a field attaining it. Finite-dimensional duality now gives both claims.
\end{proof}

\subsection{The last point of an identification}
We use the principle of separating points by solution evaluations, as in \cite{LLS}. On the interiors of $\widehat X_j$ minus $K$ take all local orientation-preserving $B$-preserving isometries matching \emph{every} paired field by pullback. Two images of one point would contradict independent value prescription there by Lemma~\ref{lem:span}. The reverse argument proves injectivity. These maps thus agree pointwise wherever their domains overlap, hence also have the same differential there. They assemble into an injective local diffeomorphism on their union. Take the component $D_0$ containing the first added open region minus $K$, where the identity works.

In this identification the two kernels coincide off the diagonal on $D_0^2$. The correction is absent on this product, where the two-sided inverse identities give the direct equation in the output slot and the transposed equation in the source slot away from the diagonal. Fix a source in that first exterior outside $K$ and continue in the output from \eqref{eq:exterior}. Then fix the output and continue in the source by the transpose equation. Each puncture preserves connectedness. Neither correction acts in these local equations. Smoothness away from the diagonal there follows by applying the sum of the two elliptic lifts on separate indices. Kernels paired with density loads transform by pullback in both covariant slots.

Suppose $D_0$ has a frontier relative to the punctured interior. Minimize coordinate distance to the complement from a sufficiently nearby inside point in a precompact chart. This gives a ball with interior in $D_0$ touching the frontier. Along a radius to contact the image is Cauchy by finite length. It cannot approach $K$ since a full neighborhood of $K$ outside it is already occupied by the identity and the map is injective. Nor can it approach the enlarged boundary. In smooth frames a subsequence of isometric differentials has an invertible limit. Six independent paired values at the first contact would then give six independent values at that boundary. The vanishing tangential electric trace leaves at most four.

Identify oriented orthonormal frames at the two interior limits by the limiting differential, taking the third axis outward normal to the sphere. Select a six-column frame of paired values $F_j$ giving the identity there and a further paired column $Z_j$ with zero value and derivative $(S,0)$, where $S=\operatorname{diag}(1,1,-2)$. It suffices to choose these data on side 1. Transport of covariant derivatives along the isometry and the vanishing value give the same data on side 2. Use on each side the real coordinates
\begin{equation}\label{eq:marker}
 X=S^{-1}\Rea [F_j^{-1} Z_j]_1 ,
\end{equation}
where the bracket selects the first three coefficients. The differential is the identity at contact. The ratio is unchanged under a common coframe change. The identification in these coordinates is therefore the identity on the common side near contact. Indeed straight segments inside the old ball joining nearby points to points of the radius have uniformly small length near the limit. Their images remain inside the second chart. The transformed sphere still has an interior tangent ball, since in graph coordinates its deviation from its tangent plane is bounded by a constant times the squared tangential distance. We have a known ball below $0$ with contact at $0$ and differences of fields and coefficients flat there.

\begin{prop}[Continuation at contact]\label{prop:contact}
In the charts \eqref{eq:marker}, $N_1=N_2$ in a neighborhood of $0$.
\end{prop}
Sections~\ref{sec:stop}--\ref{sec:jets} prove this assertion. We give the global deduction now. Equality of $N$ recovers $g,B$ smoothly by \eqref{eq:N}. Every paired field then agrees by open-set uniqueness. This extends the local identification across the frontier, a contradiction. The inverse map on the image has the same matching properties. Its local extension at an image frontier would give a forward match overlapping the original component, also impossible. Both punctured interiors are connected, so the map exhausts both. Fill $K$ identically. Any further added region is fixed pointwise by \eqref{eq:exterior} and two-point separation, and its interface by continuity.

Remove the added regions and interfaces. Interior path metrics complete to the compact original bodies by smooth boundary half-ball charts. The resulting distance isometry preserves the boundary and the unique short minimizing normal segments to it. It is smooth there by using normal coordinates and its smooth action on a fixed inner slice. To cover the entire patch, repeat with a fixed anchor disk and a second disjoint disk at a time, enlarging the anchor slightly to include its rim. All resulting isometries coincide by uniqueness on the anchor. This proves Theorem~\ref{th:main} given Proposition~\ref{prop:contact}, also for disconnected measured sets.

\section{Scales at a possible contact}\label{sec:stop}

\subsection{Dilation and inverse normalization}
Use $X=\lambda x$, $0<\lambda\ll1$, keeping undilated components evaluated at $\lambda x$. Suppress that evaluation in coefficients. Then
\[
 L_{j,\lambda}=\curl-\lambda N_j,\qquad
 \cP_j U=\delta_{g_j}(\dd U-\lambda *_{g_j}B_jU)
       +\dd\big(B_j^{-1}\delta_{g_j}(B_j U)\big).
\]
For $\cP_j^{\ctr}$ use $B_j^\T$ in this formula. Each homogeneous first-order solution satisfies its lift since $\lambda>0$. Principal metrics tend smoothly to $I$ on every fixed bounded chart. Lower coefficients are uniformly smooth there. The true kernels in transpose order are normalized as
\begin{equation}\label{eq:normal}
 P_j(x,y)=\lambda^3 G_j(\lambda y,\lambda x)^\T,\qquad
 L_{j,\lambda,x}^\T P_j=L_{j,\lambda,y}P_j=\lambda\delta(x-y) I_6 .
\end{equation}
Here and below $x$ operators act on columns and $y$ operators on transposed rows, transposing the result back. The identities are local in the contact charts by two-sided inversion and the remote supports. The factor is $\lambda^4\delta(\lambda(x-y))=\lambda\delta(x-y)$. More explicitly, integrating the first kernel identity in $x$ against a compact direct test is the inverse applied to the differential of the test, with the material term included. The other identity differentiates the output of the inverse. The finite-rank terms vanish since each test and each evaluation stays away from $K$. The scaled inverse $\cI_j$ uses a load $\lambda^{-1}f(X/\lambda)$ in the original chart, extended by zero, and reads the result at $\lambda x$. Its transpose kernel is $P_j/\lambda$.

Unitary dilation gives a uniform local $L^2$ operator bound for $P_j$ itself. For balls of radius comparable to $d=|x-y|$ with separated closures, derivative evaluation of order $l_x$ on the output costs $C d^{-3/2-l_x}$ by the lift and interior rescaling. Thus the representing row on the source ball has this $L^2$ bound. There the other equation is homogeneous, giving a second factor $C d^{-3/2-l_y}$ by interior evaluation. Consequently
\begin{equation}\label{eq:pole}
 |\partial^l P_j(x,y)|\le C_l |x-y|^{-3-l},\qquad x\ne y .
\end{equation}
These bounds hold on fixed compact ranges with chart room and uniformly on our small contact chart. They are only bounds for the actual inverses off their diagonals.

\step{Why keep a distribution}
In a constant Euclidean eigenchannel with $t_c=\lambda\kappa\ne0$, let $\phi=e^{it_c|x|}/(4\pi|x|)$. A fundamental tensor of $\curl-t_c$ is
\[
 (\curl+t_c)(\phi I)+t_c^{-1}\nabla\nabla^\T\phi .
\]
Composition cancels $\nabla\Div$ and gives $(-\Delta-t_c^2)\phi I=\delta_0 I$. The Hessian contains the spherical principal value of $(3nn^\T-I)/(4\pi|x|^3)$ for $n=x/|x|$, locally integrable terms and $-I\delta_0/3$. Indeed twice integrating off a small ball gives only a point mass in addition to the principal value for the Newtonian term, fixed by rotation symmetry and its Laplacian. The normalized contact coefficient is $-1/(3\kappa)$. Annular estimates cannot recover it. The off-diagonal Hessian matters even for a surface integral. Take the first column of this fundamental tensor and pair its outward normal cross product on $|x|=a$ with the direct wave $e^{it_c x_3}(1,i,0)^\T$. The integral is one by Stokes and the point source. If we omit the Hessian, the contribution of $t_c\phi I$ tends to zero as $a\to0$, and the curl term gives only
\[
 \frac{1}{4\pi}\int_{S^2}(I-nn^\T)e_1\cdot(1,i,0)^\T\,\dd S=\frac23 .
\]
Here $\partial_a\phi=-1/(4\pi a^2)+O(1)$. The surface test distinguishes the ordinary parts of the kernels. The point mass itself is fixed by the distributional inverse identity.

\subsection{Fitting fields and measuring differences}
Write $\cD U$ for the two symmetric trace-free parts of the coordinate first derivatives in the Euclidean frame. Values and $\cD$ give coordinates on allowed first jets by Lemma~\ref{lem:span} at the limiting metric and continuity nearby. Complete $F,Z$ from \eqref{eq:marker} to sixteen paired fields, ten vanishing at zero with spanning free first derivatives. Divide those ten by $\lambda$ after dilation. They converge smoothly to linear fields and the six frame columns to constants. Their jet matrix stays uniformly invertible on fixed compact sets since translation on the limiting polynomials is triangular with identity on each graded piece.

Define the matrix functions $A,P$ by the exact fit on these sixteen pairs and put
\begin{align}
 U_2-U_1&=A U_1+P\cD U_1,\label{eq:fit}\\
 \Delta N&=N_2-N_1,\qquad
 J=|j^3A|+|j^4P|+|j^3\Delta N| .\label{eq:jetnorm}
\end{align}
Here $|j^l|$ sums absolute component derivatives through order $l$, and $P$ without subscript is a fit coefficient. All fixed-order derivatives of the fit are uniformly bounded and decay faster than every power of $\lambda$ on fixed compacts by Taylor expansion from the common side. Differences of lift coefficients are bounded by $CJ$ pointwise, using smooth recovery from $N$ and at most two material derivatives in the lifts. There is no inverse dilation in these coefficients.

\subsection{Center geometry}
As in \cite[\S3]{CFKU}, change the metrics conformally to $\gamma_j=e^{-2\eps x_3}g_j$ for small fixed $\eps>0$ and set $D=d_{\gamma_1}(x,y)$. Let $\psi$ be signed $\gamma_1$-distance upwards from $x_3=-\delta|x'|^2$ with $0<2\delta\ll\eps$. At the limiting origin the tangential Hessian is $(2\delta-\eps)I_2$ by the conformal connection formula. Its normal row vanishes by the eikonal equation. In a fixed small collar,
\[
 | \dd\psi|_{\gamma_1}=1,\qquad
 \nabla^2_{\gamma_1}\psi\le -c_0(\gamma_1-\dd\psi\otimes\dd\psi).
\]
The upper graph of the dilated known ball is $-O(\lambda)|x'|^2$ on bounded sets. The reference surface except zero and the part just below it are known. With normal footpoint coordinates $u$ set
\[
 Y=\{|u|\le R_0,\ |\psi|\le3t_0\},\qquad t=\psi-t_0,\qquad
 0<t_0\ll\delta R_0^2,\quad |t|<1/16.
\]
Use a slightly larger collar throughout. All distances used near the diagonal are local distances in this collar. We take the radii small enough that the short geodesics remain in its interior. The region $|u|\ge R_0/2$ in $Y$ is strictly known, by the footpoint depth and $O(t_0)$ travel. Choose a product cutoff $\chi$ compactly supported inside $Y$, one on $|u|\le R_0/2$, $|\psi|\le1.5t_0$, with lateral transition in $0.6R_0<|u|<0.8R_0$, lower transition strictly below zero and upper transition above $1.6t_0$. Choose $2R$ within a common normal radius and the chart buffer.

For large even $m$ and $0<s\le1$ set
\begin{equation}\label{eq:weights}
 \begin{aligned}
 w_s(t)&=s\log(1+e^{t/s}),& r=r_s&=w_s^m,& r_0&=(t_+)^m,\\
 \beta&=\partial_t\log r,& z&=r^{1/18},&
 h_j&=r(\cdot)^{-2}\gamma_j,\quad h=h_1 .
 \end{aligned}
\end{equation}
Use $\ell=\ell_s=d_h(x,y)$. Bare $r,z,\beta$ refer to the center $y$. The metric $h$ uses the same function $r_s$ evaluated at each point. The derivative of $w_s$ in $s$ is the positive binary entropy of $\partial_t w_s$. Uniformly on the larger collar $0<w_s\le\rho<1$, $|\dd w_s|_{\gamma_1}\le1$ and
\begin{equation}\label{eq:small}
 \begin{aligned}
 \beta&=m(1-e^{-w_s/s})/w_s\asymp m/(s+w_s),\qquad \partial_t\beta\le0,\\
 |\partial^i\log r|&\le C_i\beta^i \quad(i\ge1),\qquad
 \sup r^a\beta^b\le C_b m^b\rho^{ma-b}=o(1)\quad(a>0,\ b\ge0).
 \end{aligned}
\end{equation}
The last assertion holds for fixed exponents as $m\to\infty$. For the derivative bounds write $\log\log(1+e^v)$ as $v$ plus a smooth function of $e^v$ for $v=t/s\le1$ and as $\log(v+\log(1+e^{-v}))$ for $v\ge1$. Monotonicity follows from the displayed formula for $\beta$. Require $10\sup z<R/4$.

\step{Stopping rule}
Take
\begin{equation}\label{eq:stop}
 s_\lambda=\min\{s\in[0,1]\mid J\le r_s^4\text{ on }Y\}.
\end{equation}
Identify boxes by normal parameters. For fixed $m$ and small dilation, continuity, compactness and flatness give existence and $s_\lambda\to0$. If $s_\lambda=0$, $J=0$ on $\psi<t_0$ and the contact proposition follows. Otherwise, at some $y_*$,
\begin{equation}\label{eq:saturation}
 J(y_*)=d_*=r_*^4=w_*^{4m}>0,\qquad w_*\longrightarrow0 ,
\end{equation}
where stars indicate evaluation at the stop and this point. Indeed strict inequality everywhere would permit a smaller $s$. The point cannot be known, so $0<\psi_*\le t_0+w_*$. Thus $\chi=1$ around it with a fixed buffer for small dilation. Throughout $s_\lambda\le s\le1$ we have
\begin{equation}\label{eq:disc}
 |j^1(\gamma_2^{-1}-\gamma_1^{-1})(y)|\le C r_s(y)^4 .
\end{equation}

\step{Order of choices}
All local estimates with constant $C$ below hold before fixing large $m$, under their stated band and discrepancy assumptions. Choose $m$ for these estimates and the absorption in Section~\ref{sec:shell}, with $m>13$. Next fix a range of positive separations depending on $m$, and then restrict $0<\lambda<\lambda_m$. Only now take the stop and continue down to it if positive. A constant $C_m$ may depend on the fixed range but is uniform in this last dilation and its stop. The continuation down to a positive stop need only have finite cost separately for each stop.

\section{Continuation subject to both curl equations}\label{sec:cross}
We give the product argument following \cite[\S3]{connection} and \cite[Appendix A]{GA}. The central restriction is that the two spaces to which interpolation is applied consist of physical fields. All statements concern positive dilation. Limiting metrics only serve to choose strict inequalities.

\subsection{Single-variable interpolation}
Let $\mathcal L$ have scalar principal part $-\Delta_g I$ and smooth matrix lower terms. A noncritical real weight $\varphi$ is strict if
\[
 \nabla^2\varphi[e]+\nabla^2\varphi[v]>0,\qquad
 e=\nabla\varphi/|\dd\varphi|,\quad v\perp e,\quad |v|=1 ,
\]
where brackets denote quadratic evaluation. On compact strict sets with tests supported in their interiors, for large $\tau$,
\begin{equation}\label{eq:carleman}
 \tau^3\|u\|_2^2+\tau\|\nabla u\|_2^2
 \le C\|e^{\tau\varphi}\mathcal L e^{-\tau\varphi}u\|_2^2.
\end{equation}
Indeed the conjugated principal part is the sum of
$A_0=-\Delta_g-\tau^2|\dd\varphi|^2$ and
$B_0=\tau(2\nabla\varphi\cdot\nabla+\Delta_g\varphi)$. Twice integrating by parts gives
\[
 2\Rea(A_0u,B_0u)=\int\!\left(
 4\tau\nabla^2\varphi(\nabla u,\nabla\bar u)
 +4\tau^3\nabla^2\varphi[\nabla\varphi]|u|^2
 -\tau\Delta_g^2\varphi\,|u|^2\right)\dd V_g .
\]
Add $4\tau\Rea(A_0u,bu)$ for smooth real $b$ strictly between the negative minimum tangential Hessian and the normal Hessian, using a partition of unity. This adds $4\tau b|\nabla u|^2-4\tau^3 b|\dd\varphi|^2|u|^2$ under the integral up to $O(\tau)|u|^2$. The combined tangential and cubic coefficients are positive. The added pairing costs at most half the $A_0$ square and $C\tau^2\|u\|_2^2$. Mixed derivatives cost a small tangential fraction and $C\tau\|\partial_e u\|_2^2$, bounded using $\|\partial_e u\|_2^2\le C(\tau^{-2}\|B_0u\|_2^2+\|u\|_2^2)$. Summing components absorbs the squared conjugated lower terms $O(\|\nabla u\|_2^2+\tau^2\|u\|_2^2)$. This proves \eqref{eq:carleman}, including for the sum of two lifts on separate indices in a product metric.

The Euclidean weight $1/R'$ on an annulus of radius variable $R'$ has radial and transverse Hessians $2/(R')^3,-1/(R')^3$. Strictness persists for nearby metrics. For a solution cut off with an inner transition inside the observed set and an outer transition inside the whole domain, bound commutators by interior estimates on buffered neighborhoods. For least inner transition radius $R_i$, target radius $R_t$ and first outer radius $R_o$ in increasing order, divide by the target exponential. The two bounds have factors
$e^{\tau(1/R_i-1/R_t)}$ on the observed norm and $e^{\tau(1/R_o-1/R_t)}$ on the full norm. Balance them to get exponent
\begin{equation}\label{eq:alpha}
 \alpha=(1/R_t-1/R_o)/(1/R_i-1/R_o)
\end{equation}
on the observation. Bounded balancing parameters use the full norm, and zero observation allows $\tau\to\infty$. Include the observed interior. Small normalized charts and finite chains of balls prove open-set uniqueness on connected domains and interpolation with some positive exponent on compact subsets from any nonempty interior open set. These estimates are uniform on fixed buffered configurations under smooth metric convergence and bounded smooth lower terms.

\subsection{Extension from two arms}
\begin{lemma}[Cross extension]\label{lem:cross}
On bounded connected factor domains $D_i$ take the closed $L^2$ spaces solving the equations $L_{1,\lambda}^\T u=0$ and $L_{2,\lambda}u=0$, respectively. Suppose open observations $S_i$ and outputs $O_i$ compactly inside $D_i$ satisfy
\[
 \|u\|_{L^2(O_i)}\le C\|u\|_{L^2(S_i)}^{\alpha_i}
       \|u\|_{L^2(D_i)}^{1-\alpha_i},\qquad 0<\alpha_i<1,\quad
       \alpha_1+\alpha_2>1 .
\]
A consistent $L^2$ tensor solving both equations on
$(D_1\times S_2)\cup(S_1\times D_2)$ extends to $(O_1\cup S_1)\times(O_2\cup S_2)$ with both equations and norm bounded by a constant times the sum of the arm norms.
\end{lemma}
\begin{proof}
The spaces are closed by distributional testing and inherit all interior estimates from the lifts. Use an orthonormal basis $h_l$ diagonalizing the square of restriction to $S_1$ (restriction followed by its Hilbert adjoint). The restricted basis is orthogonal with norms $\mu_l>0$ by uniqueness. In decreasing order $\mu_l\le C_N l^{-N}$ for every fixed $N$. Indeed Fourier truncation after a compact cutoff equal to one on $\overline S_1$ in a containing box has rank $O(K^3)$ and error $O_j(K^{-j})$ for every $j$ by interior estimates. This proves compactness and the asserted singular value bound by min--max.

Expand the first arm in $h_l$. Extend its coefficients to $D_2$ by contracting the second arm on $S_1$ with $\overline h_l/\mu_l^2$. Orthogonality gives the same coefficients on $S_2$. These extensions solve the second equation with norms at most $M$ on $S_2$ and $M/\mu_l$ on $D_2$ if $M$ bounds the arm norms. On the output product the $l$th tensor has norm at most
\[
 C M\mu_l^{\alpha_1+\alpha_2-1}.
\]
This is summable and uses no lower bound on singular values. On $O_1\times S_2$ and $S_1\times O_2$ the corresponding powers are $\alpha_1,\alpha_2$. Any part of the second arm orthogonal in $S_1$ to the closed span of the restrictions vanishes, since pairing with each such orthogonal test gives a second solution zero on $S_2$. Thus the series agrees with both arms on their overlaps. Both physical equations pass to distributional limits. The elliptic sum gives smoothness and smaller-set derivative estimates.
\end{proof}

The method of common orthogonal bases in extension problems has a classical antecedent for separately harmonic functions \cite{Zer}. Here the constraint enters before diagonalization. In particular the bare equation $\curl U=0$ at $\lambda=0$ would not give these interior estimates.

There is a second way to see the role of the constraints. Suppose both separate lifts have been extended to a connected product region with physical agreement on an open subset. In one variable set $R'=\dd U-\lambda\starG BU$ and $q=B^{-1}\delta_g(BU)$ with the appropriate channel matrix. Then $\delta_g R'+\dd q=0$ gives $\delta_g\dd q=0$. The other lift commutes, so open-set uniqueness for the sum gives $q=0$. Now $R'$ is coclosed and $\dd R'=\lambda\starG B q=0$. Its Hodge Laplacian vanishes and the other lift still holds, so $R'=0$ as well. Repeat in the other variable. Solving only the sum would leave this reasoning unavailable.

\subsection{A local geometric test}
\begin{lemma}\label{lem:strict}
Let $\Phi=0$ be a product level with both partial gradients nonzero at a point. Put $a_i=\nabla_i\Phi/|\dd_i\Phi|^2$ and $Q=\nabla^2\Phi$ in the product metric. Extension from $\Phi>0$ holds locally if
\begin{equation}\label{eq:strict}
 Q[(a_1,-a_2)]+Q[(v_1,v_2)]>0,\qquad
 v_i\perp a_i,\quad |v_i|=|a_i| .
\end{equation}
It uses only compactly buffered arm data strictly above the level.
\end{lemma}
The sign is unchanged under positive rescaling of a defining function, since both test vectors are tangent to the level. Separate conformal changes preserve the $a_i$ and allowed $v_i$. Indeed in each slot the Hessian correction for a conformal factor $e^{2f}$ on a vector $v$ is $-2\dd f(v)\dd_i\Phi(v)+|v|^2\dd f(\nabla_i\Phi)$, and the corrections cancel in the sum of the two evaluations.

\begin{proof}
We first split the Hessian. For sufficiently large $C_0$ there exist strict single-factor Hessians $Q_i$ for the given covectors with
\[
 Q+C_0\dd\Phi^{\otimes2}>Q_1\oplus Q_2 .
\]
Indeed separate the open sum of the positive definite cone and the strict block cones. Its nonzero dual tests are positive semidefinite matrices with diagonal blocks
$c_i a_i^{\otimes2}+S_i'$, where $c_i\ge0$ and $S_i'$ is positive semidefinite tangential of trace $c_i|a_i|^2$. This follows by spectral decomposition of the cone generated by $a_i^{\otimes2}+v_i^{\otimes2}$. Normalize total trace to one. By compactness it suffices to test $Q$ on the matrices killing $\dd\Phi$. Viewed as covariances, the two scalar coordinates measured by $\dd_i\Phi$ are then opposite with equal variance $c>0$. They are uncorrelated with both tangential parts by the block description. Thus the normal covariance is $c(a_1,-a_2)^{\otimes2}$. For the remaining tangential covariance the two block traces are prescribed. Every extreme point has rank one, since on a range of rank at least two a symmetric perturbation has at least three parameters and can preserve both traces with either sign while retaining positivity for small size. Dividing the extreme tests by $c$ gives precisely \eqref{eq:strict}.

Realize the partial covectors and $Q_i$ by smooth functions $s_i$ vanishing at the point. In factor coordinates $(s_i,u_i)$ Taylor expansion gives
\[
 \Phi+C_0\Phi^2/2\ \ge\ s_1+s_2+c\sum_i(s_i^2+|u_i|^2),\qquad
 \partial_{s_i}\Phi>0
\]
locally, with $1+C_0\Phi/2>0$. The weights $\phi(s_i)=s_i-\kappa s_i^2$ remain strict for some small $\kappa>0$. In boxes
$-h_0<s_i<h_0+4e_0$, $|u_i|<R'$ choose $h_0\ll (R')^2$ and then $e_0\ll\kappa h_0^2$. Use bottom and top transitions in $\pm h_0+[2e_0,3e_0]$ and lateral transitions between $R'/2$ and $3R'/4$. Observe compactly buffered neighborhoods of the top and lateral derivative supports, contained in $s_i>h_0+e_0$ or $|u_i|>R'/3$, and a core slice near $s_i=h_0+5e_0/4$. Each closed observation times the opposite closed box lies strictly above the level by the top sum or the lateral quadratic gap.

Apply \eqref{eq:carleman} to the cutoff solution. Only the bottom derivative needs the full norm. Balancing as in \eqref{eq:alpha} gives on a core from $-e_0$ through the slice the exponent
\[
 \frac{\phi(-e_0)-\phi(-h_0+3e_0)}
      {\phi(h_0+3e_0)-\phi(-h_0+3e_0)}>\frac12
\]
by its limit $1/2+\kappa h_0/2$ as $e_0\downarrow0$. Lemma~\ref{lem:cross} therefore extends the tensor. From any sufficiently near positive point raise one $s_i$ to the observed slice inside the larger core. This increases $\Phi$ throughout the path and identifies the germ with the original solution by uniqueness.
\end{proof}

\subsection{Finite gluing on a cylinder}\label{sec:glue}
Consider a compact cylinder in smooth base and level coordinates $(p,\tau)$ with an open seed containing the top and sides, upward closed on vertical fibers. Use charts on a slightly larger neighborhood. Suppose \eqref{eq:strict} holds off the seed for the levels of $\tau$. Then a single solution extends from the seed over the cylinder.

For each nonseed point $P$ apply the preceding construction with defining function $\tau-\tau(P)$. Take its boxes inside the base and below the top. The closed input arms lie at $\tau>\tau(P)+g_P$ for some $g_P>0$. Shrink the output to a product in base and level coordinates with $|\tau-\tau(P)|<g_P/3$. From every point of this smaller product the path to an observed slice lies in the larger core and increases the \emph{same} coordinate $\tau$. Include seed neighborhoods, then choose a finite subcover. Choose a step smaller than a quarter of the Lebesgue number in product coordinates and a quarter of all positive gaps, also smaller than the width of a top seed collar.

Suppose the tensor has been constructed above $b$ and on the seed, starting inside the top collar. At each base point use a member covering a small base neighborhood times $b\pm2\,\mathrm{step}$, truncated at the ends of the cylinder. For a nonseed member the input arms lie strictly above $b$. To see that it agrees with the previous solution above $b$, start at any point of this narrow product above $b$. Follow the path in the larger core to the observed slice. Every point on the path remains above $b$, where the previous solution exists. At the end the two solutions agree on an open neighborhood in an input arm. Uniqueness for the sum along the path gives agreement at its starting point. On overlaps of these narrow products every vertical segment into the upper half reaches common data. This works also on intersection with the seed by upward closure. Uniqueness for the elliptic sum therefore identifies the extensions on each overlap component. Descend one step and repeat. At the bottom retain a neighborhood by the straddling products, using seed neighborhoods at the sides. Equivalently one may thicken the cylinder slightly at the bottom before choosing the cover.

There is a useful distinction between the coordinates for the boxes and those for gluing. A box used to construct a solution has the two separate factor coordinates $(s_i,u_i)$. We compare the resulting solutions only after restricting to products in the common coordinates $(p,\tau)$. The latter products have a common vertical interval at each step. This is why no connectedness assumption on arbitrary intersections of the original boxes is needed.

On a fixed cylinder for limiting metrics choose all boxes, gaps and paths with strict margins. They persist for small smooth perturbations. Buffered restrictions at each of finitely many steps and the bounds in Lemma~\ref{lem:cross} give uniform bounds on smaller compact outputs for uniformly smooth lower coefficients and uniformly bounded seed data on the required compact subsets. On a cylinder depending on a positive stop we will use only existence at that stop.

\section{Reaching the comparison band}\label{sec:band}
At a positive stop we need a smooth tensor $G$ on a neighborhood of
\begin{equation}\label{eq:band}
 y\in Y,\qquad 2r(y)/3\le D\le 2R,\qquad
 L_{1,\lambda,x}^{\T}G=0,\quad L_{2,\lambda,y}G=0 .
\end{equation}
Start off the diagonal with $P_1$ for $y$ in the known ball and $P_2$ for $x$ there. Both equations hold on each arm by agreement in the known variable. The arms coincide on their overlap by Section~\ref{sec:global}.

\subsection{The opening at fixed separation}
\begin{lemma}\label{lem:fixed}
For any fixed $B',d'>0$ the two arms extend to a neighborhood of $|x|,|y|\le B'$, $|x-y|\ge d'$ for sufficiently small $\lambda$. On this target all fixed derivative bounds are uniform in $\lambda$, with constants allowed to depend on the target.
\end{lemma}
\begin{proof}
We detail the initialization of \cite[\S3]{connection}, \cite[Appendix A.4]{CFKU} and \cite[Lemma 4.1]{GA} because the chart needed here may be very large. First construct an opening
\begin{equation}\label{eq:opening}
 \min(x_3,y_3)<c_* |x-y|
\end{equation}
on any compact range of positions and positive separations. Fix its aperture before deciding that range.

Work at unit scale about a plane point $x_0$ with third coordinate zero. In the $y$ variable use the annulus of radii $1/2,2$, observed on a small ball about $-e_3$ in centered coordinates, with connected output containing the closed radii $0.8$ through $1.2$. Chains of balls give some exponent $\alpha_2>0$. In $x$ use a ball of radius $3\theta$ centered at $-\theta e_3$, $4\theta<1/2$. Observe to radius $(1-\nu)\theta$ and take output to $\theta+c'$. With the inner transition just inside the observation and outer transition at $2\theta$, \eqref{eq:alpha} tends to one as $\nu,c'$ and the inner buffer decrease. Choose a strict sum greater than one. Both observations are inside their outputs and the two domains have separated closures. The exponents can be chosen before bounding the lower terms. Indeed the radii fix the exponents in \eqref{eq:alpha}, whereas a larger Carleman threshold changes the multiplicative constant. These choices can be made in the Euclidean limit. On each subsequently fixed compact range of scales $s'>0$ and positions both observed sets lie strictly in the known ball for sufficiently small dilation. Lower terms after rescaling are bounded, strictness persists and \eqref{eq:pole} bounds both arms. Use Lemma~\ref{lem:cross} also in the reverse configuration.

Inside the outputs take comparison products
\[
 B(x_0,\kappa s')\times
 \{(1-\zeta)s'<|y-x_0|<(1+\zeta)s'\}
\]
and their reverses. Retain smaller products with $\zeta/2$ and $\kappa'\ll\min(\kappa,\zeta)$. At retained overlaps the scales differ by at most a factor two. Fix $\nu_0\ll\kappa'\min s'$. For like orientations lower the near-plane variable by its positive height part plus $2\nu_0$. For opposite orientations lower both by the larger positive height part plus $2\nu_0$. The margins keep these paths in both larger products, and at their ends at least one variable is strictly known. If $\lambda$ is sufficiently small on the chosen compact range then heights below $-\nu_0$ are known. At a fixed known $x$ in the first output, the solution on the second observation is $P_1=P_2$. Uniqueness in the second variable gives $P_2$ on its entire output. Interchanging the slots proves the other agreement. Thus the germs agree in an open neighborhood at the end of each path. Uniqueness for the sum identifies them back along it. In the opposite-orientation comparison each displacement is at most $2\kappa's'+2\nu_0$ in either scale, smaller than both the ball and annulus buffers after the stated choices.

For other points in \eqref{eq:opening} project the lower point to the plane as $x_0$ and use the distance of the other point to $x_0$ as $s'$. Taking $c_* /(1-c_*)<\kappa'$ with slack, and $\nu_0$ small compared with the minimum separation, puts the lower point inside the retained ball. The scale and location ranges may always be enlarged first, and a slightly smaller aperture gives compact buffers.

\step{Sweeping the rest}
Put $x=y+R'\omega$, $|\omega|=1$, and take the level coordinate $a'$ given by
\[
 T'=M'+y_3+\epsilon'|y'|^2,\quad R'=a'(T')^{1+\sigma},\quad
 y_3\ge-B'-1,\quad T'\le T_0,\quad M'>B'+3 .
\]
Here $\sigma>0$ is an auxiliary exponent. The opening is upward closed in $a'$ since its condition is $y_3<(c_*-\min(0,\omega_3))R'$. At a fixed level use $\Phi=(|x-y|^2-(R')^2)/2$, which defines the same positive side. Write $b'=\nabla R'$. At Euclidean metrics the partial gradients are $R'\omega,-R'(\omega+b')$. Multiply the two test vectors in \eqref{eq:strict} by $R'$ and combine their components as
\[
 U=\omega+iv,\quad V=\frac{\omega+b'}{|\omega+b'|^2}+iw,\qquad
 v\perp\omega,\ |v|=1,\quad w\perp\omega+b',\ |w|=|\omega+b'|^{-1}.
\]
The Hessian sum is $|U-V|^2-|b'\cdot V|^2-R'\nabla^2R'(V,\bar V)$. Since $\omega\cdot(U-V)=b'\cdot V$, this becomes
\begin{equation}\label{eq:project}
 |\pi_{\omega^\perp}(U-V)|^2-R'\nabla^2R'(V,\bar V).
\end{equation}
Off the opening $y_3\ge c_*R'$, so $|b'|\le4/c_*$ for small $\sigma,\epsilon'T_0$. Fixed neighborhoods of $b'=-\omega,-2\omega$ are in the opening. Indeed $\nabla T'$ tends uniformly to $e_3$ as $\epsilon'T_0$ decreases, since $\epsilon'|y'|^2\le T_0$, and there
\[
 x_3/R'\le (1+\sigma)|\nabla T'|/|b'|+\omega_3<c_* .
\]
The right side approaches $0$ or $-1/2$ at the exceptional configurations. 
For an explicit lower bound write $\omega+b'=t'e$, $|e|=1$, and $\pi=\pi_{\omega^\perp}$. Then $|\omega\cdot w|\le|\pi e|/t'$ since $w\perp e$. Consequently the projected square $Q_*$ satisfies
\[
 \begin{aligned}
 Q_*&=(t')^{-2}|\pi e|^2+|v-\pi w|^2
        \ \ge\ (t')^{-2}|\pi e|^2,\\
 Q_*&=(t')^{-2}|\pi e|^2+1+(t')^{-2}
              -|\omega\cdot w|^2-2v\cdot w
        \ \ge\ (1-1/t')^2 .
 \end{aligned}
\]
For $\omega\cdot e\ge0$ use
$|b'|^2=(t'-1)^2+2t'(1-\omega\cdot e)
\le(t'-1)^2+2t'|\pi e|^2$.
On the remaining compact range with $\omega\cdot e\le0$ the two lower bounds could vanish together only at $b'=-2\omega$, already excluded. Thus $Q_*\ge c_1|b'|^2$ throughout the required set. Direct differentiation gives $R'|\nabla^2 R'|\le(\sigma+2\epsilon'T_0)|b'|^2$. The vector $V$ stays bounded outside the exclusions, so this cost is smaller than the gain for small choices.

Fix exclusions and small $\sigma$, then choose positive $a_{\min}<a_{\max}$ with
\[
 a_{\min}(M'+B'+1)^{1+\sigma}<d',\qquad
 c_*a_{\max}(M'-B'-1)^\sigma>2 .
\]
Take $T_0>2(M'+B'+1)$ so large that $c_*a_{\min}T_0^\sigma>2$. Finally take $\epsilon'>0$ small enough for the strict bounds and $\epsilon'(B')^2<1$. This cylinder has compact base, top and sides in the opening, and $|b'|$ bounded below off the opening. Only now initialize the opening over the whole enlarged range and decrease $\lambda$. Strictness persists at both actual metrics. Section~\ref{sec:glue} reaches the target with uniform bounds, any points above the top already being in the opening.

Perform this construction first on a larger target of smaller minimum separation. For instance take a larger ball of radius $4(B'+d'+1)$ and a smaller separation threshold $d'/2$. For each fixed known $y$ in the desired range, compare in $x$ on this larger open ball minus the closed ball of radius $d'/2$ about $y$. The deleted ball lies strictly inside. The remaining domain is connected and contains a common deep lower ball disjoint from all exclusions. There the original $x$ arm agrees with $P_1$ since $y$ is known. Transpose continuation gives agreement with $P_1$ on the entire required arm. Reverse the variables for $P_2$. Interior estimates on smaller targets give the derivative bounds.
\end{proof}

\subsection{Geodesic estimates on the shrinking scale}
All $o(1)$ estimates in the next two sections refer to $m\to\infty$, uniformly over the permitted positive $s$ and small dilations. On a $\gamma_1$ ball of radius $c/\beta(y)$ the values of $r,\beta$ are comparable to their central values. Indeed \eqref{eq:small} bounds derivatives of $1/\beta$ and then the variation of $\log r$. In coordinates scaled by $\beta(y)$ multiply $h$ by $(r(y)\beta(y))^2$. The resulting metric has uniform ellipticity, bounded fixed derivatives and a uniform local normal radius by the geodesic equation and inverse function theorem. For $D\le10z$, exiting that ball costs at least $c'/(r\beta)$ in $h$-length, larger than the local path since $z\beta=o(1)$.

Write $\delta_1=r\beta$, $\eta=\ell r\sqrt\beta$. On this scale away from the diagonal,
\begin{equation}\label{eq:distance}
 \begin{aligned}
 \ell&=(1+o(1))D/r,& \partial_D\ell&=(1+o(1))/r,\\
 |\nabla^2_{h\oplus h}\ell|&\le C/\ell,&
 \Delta_{h,i}\ell&=2/\ell+O(\ell\delta_1^2),\\
 \nabla^2_{h,x}(\ell^2/2)&=h+O((\ell\delta_1)^2).
 \end{aligned}
\end{equation}
The radial derivative is along $\gamma_1$ rays. In the rescaled normal neighborhood Taylor expansion of squared distance along these rays gives the first line with relative errors $O(D\beta)$, including the differentiated expansion. For the other lines take parallel frames on the unit-time geodesic. The Jacobi equation has curvature coefficient $O((\ell\delta_1)^2)$. Integrating twice with fixed endpoint values gives the linear interpolation plus an error of this order in $C^1$ for bounded endpoints, by absorption in the zero-endpoint integral equation. The second variation of half squared distance is the endpoint pairing with the outgoing Jacobi derivatives. This gives the stated Hessian and trace errors, using the unit endpoint gradients of length.

There is also a signed improvement. For any two-plane $\Pi$, the conformal curvature formula gives
\[
 r^{-2}\sec_h(\Pi)=\sec_{\gamma_1}(\Pi)
   +\tr_\Pi\nabla^2_{\gamma_1}\log r
   -|\pi_{\Pi^\perp}\nabla_{\gamma_1}\log r|^2\le -c\beta .
\]
Indeed $\nabla^2\log r=\beta\nabla^2\psi+\beta'\dd\psi^{\otimes2}$, $\beta'\le0$ and every plane contains a unit level tangent. Along the geodesic the corresponding bound is uniform by the radius comparison. Identify endpoint vectors by parallel transport and use $\perp$ for projection transverse to the geodesic. Then
\begin{equation}\label{eq:index}
 \ell\nabla^2_{h\oplus h}\ell[(p,-q)]\ge c\big(
 |p^\perp+q^\perp|^2+\eta^2(|p^\perp|^2+|q^\perp|^2)\big).
\end{equation}
The length Hessian has zero radial rows by the endpoint eikonal identities. Its transverse index form after multiplication by $\ell$ bounds $\int_0^1(|J'|^2+c\eta^2|J|^2)$ for the transverse connecting Jacobi field. Split the derivative term between the squared endpoint difference and the interval trace estimate, using $\eta=o(1)$.

\subsection{The last sweep}
\begin{prop}\label{prop:band}
At any positive stop there is one smooth tensor satisfying \eqref{eq:band} and equal to $P_1$ for known centers. It has uniform $C_m$ bounds through any fixed derivative order where the upper transition of $\chi$ occurs.
\end{prop}
\begin{proof}
For $s_\lambda\le s\le1$ test $\ell_s-1/2=0$ in $h\oplus h_2$ using conformal invariance of \eqref{eq:strict}. Use the actual vectors first in the equal-metric Hessian. Its normal test is nonnegative, and by \eqref{eq:index} its transverse test gains at least $cr^2\beta$ from the first unit transverse endpoint alone. Both partial gradients are nonzero and the other endpoint vectors bounded. At $y$ we have $h_2^{-1}-h^{-1}=r^2(\gamma_2^{-1}-\gamma_1^{-1})$. By \eqref{eq:disc} its $h$-norm is $O(r^4)$ and its covariant derivative $O(r^5(1+\beta))$, since differentiation in scaled length gains $r$ and the coordinate connection costs $O(1+\beta)$. The connection difference has the latter bound as well. Only this second connection changes in the Hessian. Its cost is smaller than the transverse gain. No discrepancy estimate at the remote endpoint $x$ is used.

Parametrize by the center $y$, a $\gamma_1$-unit initial direction and the distance $D$ along the resulting ray. On these rays the levels are graphs with $r_s/3<D<2r_s/3$ by \eqref{eq:distance}. At fixed endpoints the first variation is
$\partial_s\ell_s=-\int\partial_s\log r_s\,\dd\ell_s<0$ along the short geodesic. Write $D_s$ for the graph radius at each base point. Thus $D_s$ increases strictly in $s$, giving smooth level coordinates at every positive stop. In this cylinder take $\tau$ to be the inverse function of $s\mapsto D_s$ on each ray. At $\tau=s$ the functions $\tau-s$ and $\ell_s-1/2$ define the same side and differ by a smooth positive factor locally. Thus the strict test applies to the very coordinate used for gluing. Their speeds need no uniform lower bound.

Take $d_0=(t_0/2)^m/4$. Use Lemma~\ref{lem:fixed} for $D>d_0/2$ with a smaller Euclidean threshold by uniform metric comparison, allowing room beyond $2R$. Adjoin just the known-$y$ arm, which agrees on the intersection. Both sets are upward closed along each ray. Adding arbitrary known-$x$ pieces would require a further monotonicity argument. The top is covered since $D_1>2^{-m}/3$. On the high side $t>t_0/2$ gives $D_s>(t_0/2)^m/3>d_0/2$ for every $s$. The lower and lateral sides have known centers. These strict inequalities supply open seed neighborhoods also at the corners. The finite construction of Section~\ref{sec:glue} covers the cylinder down to the bottom graph. Above the top graph the fixed seed supplies the rest of \eqref{eq:band}. Throughout the high transition,
$D\ge(2/3)(t_0/2)^m$ on the band. There the solution is the fixed extension and inherits its bounds.
\end{proof}

In particular, we have neither assumed a continuation on a full punctured square for unequal metrics nor obtained a uniform cost of continuation towards the diagonal. For an obstruction on the full punctured product, see \cite[Proposition A.4]{CFKU}.

\section{An estimate with a free inner boundary}\label{sec:free}
We need the three-dimensional system version of the estimate in \cite[Proposition 5.1]{CFKU}. We include the multiplier calculation to justify the metric perturbation and uniform constant for our lifts.

\begin{prop}\label{prop:free}
Take $k=5/2$, $W=\ell^k$ and
$\mathcal O=\{y\in Y^\circ,\ \ell>1,\ D<4z\}$. Assume \eqref{eq:disc} at this scale. For smooth tensors $V$ up to $\ell=1$, supported away from the other faces,
\begin{equation}\label{eq:free}
 \int_{\mathcal O}W\beta\big(|\partial V|^2+D^{-2}|V|^2\big)\,\dd x\,\dd y
 \le C\int_{\mathcal O} W\big(|\cP^{\ctr}_{1,x} V|^2+
                      |\cP_{2,y} V|^2\big)\,\dd x\,\dd y .
\end{equation}
Here $\partial$ includes both variables and $C$ is independent of large $m$, small dilation and the positive scale parameter. No trace at $\ell=1$ is prescribed.
\end{prop}
\begin{proof}
Use a real scalar test $u$ and actual measure $\dd\mu=\dd V_{h,x}\dd V_{h_2,y}$ on $\mathcal O$. For comparison let $p,q$ be its gradients using $h$ on \emph{both} factors, in parallel frames. Set
\begin{align*}
 \cN^2&=\int W\ell^{-2}\left(|p+q|^2+
                      \eta^2(|p|^2+|q|^2)\right)\dd\mu,\\
 \cF^2&=\int W\left(|\Delta_{h,x}u|^2+|\Delta_{h_2,y}u|^2\right)\dd\mu .
\end{align*}

\step{Exact tangency}
For the identity take all operations in $h\oplus h_2$ and put
\[
 \alpha=|\dd_y\ell|_{h_2}^2,\qquad
 T=\alpha h_x^{-1}\oplus(-h_{2,y}^{-1}),\qquad
 X=T\dd\ell,\quad D_Tu=\Div_\mu(T\dd u).
\]
Since $|\dd_x\ell|_h=1$, we have $X\ell=0$ exactly. With $w=\ell^{k-1}$ integration by parts gives
\begin{equation}\label{eq:flux}
\begin{aligned}
 -2\int w(Xu)D_Tu\,\dd\mu
 &=2\int_{\ell=1}|Xu|^2\frac{\dd S}{|\dd\ell|}
     +\int W\ell^{-2}\mathcal B\,\dd\mu,\\
 \mathcal B&=2(k-1)|Xu|^2+2\ell\nabla^2\ell[T\dd u]\\
 &\quad-\ell(\Div_\mu X)T(\dd u,\dd u)+E_T,\\
 E_T&=2\ell(\nabla_{T\dd u}T)(\dd\ell,\dd u)
                  -\ell(\nabla_X T)(\dd u,\dd u).
\end{aligned}
\end{equation}
Indeed the outward conormal $-\dd\ell/|\dd\ell|$ gives the positive boundary square. Differentiating $w$ gives the first bulk square. In differentiating $Xu$ use
\[
 2\nabla^2 u(X,T\dd u)=X(T(\dd u,\dd u))-(\nabla_XT)(\dd u,\dd u).
\]
The integral of the $X$ derivative contributes only the divergence term by tangency and $Xw=0$. Setting $\alpha=1$ before this calculation would leave an uncontrolled boundary term.

\step{Perturbing the bulk}
The inverse metric and connection comparisons in Proposition~\ref{prop:band}, together with \eqref{eq:distance}, give
\[
 |\alpha-1|+\ell|\nabla\alpha|\le C r^4 .
\]
In fact differentiate $(h_2^{-1}-h^{-1})(\dd_y\ell,\dd_y\ell)$ and use $\ell r\beta=o(1)$. Replacing just $\mathcal B$ by its equal-metric expression costs $Cr^4(|p|^2+|q|^2)$, including $E_T$, the divergence and Hessian changes. This is $o(\eta^2)(|p|^2+|q|^2)$ because $r^4/\eta^2\le r^2/\beta$. Keep the actual measure.

In the equal expression $Xu$ measures the longitudinal component of $p+q$ up to sign. The transverse sum and transverse endpoint squares are controlled by \eqref{eq:index}. The remaining divergence uses
\[
 \ell|\Delta_{h,x}\ell-\Delta_{h,y}\ell|
      \le C\ell^2(r\beta)^2=o(\eta),\qquad
 \big||p|^2-|q|^2\big|\le |p+q|(|p|+|q|).
\]
The first bound is small compared with $\eta$ because $\ell r\beta^{3/2}\le C z\beta^{3/2}=o(1)$. Keeping the difference of squares is essential for this bound. On the left of \eqref{eq:flux},
\[
 \begin{aligned}
 |Xu|&\le |p+q|+Cr^4(|p|+|q|),\\
 D_Tu&=\alpha\Delta_{h,x}u-\Delta_{h_2,y}u+
                          \langle\dd_x\alpha,\dd_x u\rangle_h .
 \end{aligned}
\]
For the last term, $|\dd_x\alpha|_h\le Cr^4/\ell$. Its norm in $L^2(W\dd\mu)$ is therefore at most $C\sup(r^4/\eta)\cN=o(\cN)$. By Cauchy--Schwarz, discarding the favorable flux,
\begin{equation}\label{eq:transverse}
 \int W\ell^{-2}(|p+q|^2+\eta^2|p^\perp|^2)\dd\mu
 \le C\cN\cF+o(1)\cN^2 .
\end{equation}

\step{The relative radial derivative}
At fixed $y$ take $Y'=(W-1)\nabla_{h,x}(\ell^2/2)$, zero at the inner face. Integration of $-2(Y'u)\Delta_{h,x}u$ gives the form $2\sym\nabla Y'-(\Div Y')h$ on $p$. Using $\nabla W=kW\nabla\ell/\ell$ in this factor and \eqref{eq:distance}, its value in dimension three is
\[
 ((k-1)W+1)|p|^2-2kW|p^\perp|^2+O(W(\ell r\beta)^2)|p|^2 .
\]
Multiply by $r(y)^2\beta(y)$ and integrate in $y$. The original pairing is bounded by $2\sup\eta\,\cN\cF$ since $|Y'|\le W\ell$. Since $W r^2\beta=W\ell^{-2}\eta^2$, the negative transverse term is controlled by \eqref{eq:transverse}. In particular
\[
 \begin{aligned}
 (k-1)\int W\ell^{-2}\eta^2|p|^2\,\dd\mu
 &\le 2k\int W\ell^{-2}\eta^2|p^\perp|^2\,\dd\mu\\
 &\quad+2\sup\eta\,\cN\cF+o(1)\cN^2 .
 \end{aligned}
\]
Use $k>1$ and $|q|^2\le2|p+q|^2+2|p|^2$ to get $\cN^2\le C\cN\cF+o(1)\cN^2$. Absorb. For the value term use
\[
 \Div_{h,x}(W\nabla_{h,x}\log\ell)
 =W\ell^{-2}\big(k+1+O((\ell r\beta)^2)\big).
\]
Its inner flux is negative. Multiply by $r^2\beta u^2$ and integrate by parts in $x$. With $I_0=\int W r^2\beta\ell^{-2}|u|^2\,\dd\mu$ the resulting inequality is $cI_0\le2 I_0^{1/2}\cN$, by Cauchy--Schwarz. We obtain
\begin{equation}\label{eq:metric}
 \int W r^2\beta\big(|p|^2+|q|^2+\ell^{-2}|u|^2\big)\dd\mu\le C\cF^2 .
\end{equation}

\step{Returning to the lifts}
Put $S_0(x)=e^{\eps x_3}r(x)$, $b_0=\log S_0$, so $h_j=S_0^{-2}g_j$. In each variable
\[
 S_0^{5/2}(-\Delta_{g_j})S_0^{-1/2}
 =-\Delta_{h_j}+S_0^2\left(\tfrac12\Delta_{g_j}b_0
                                      -\tfrac14|\dd b_0|_{g_j}^2\right),
\]
since $\Delta_{h_j}=S_0^2(\Delta_{g_j}-\nabla_{g_j}b_0\cdot\nabla)$. Thus the conjugated lifts have remaining first-order coefficients $O(r)$ in scaled norm and zeroth-order coefficients $O(r^2\beta^2)$ at either endpoint. Summing \eqref{eq:metric} over real and imaginary components, the squared cost relative to the left is $O(\sup(\beta^{-1}+\ell^2r^2\beta^3))=o(1)$. Absorb and use $u=(S_0(x)S_0(y))^{1/2}V$ componentwise. The squared factors $S_0(x)^5S_0(y)$ or the reverse cancel the volume $\dd\mu\asymp r^{-6}\dd x\,\dd y$ up to uniform constants. The left gives weights comparable to $W\beta$ on coordinate derivatives and $W\beta D^{-2}$ on values. Differentiating the prefactor costs $CW\beta^3 |V|^2$, absorbed by $D\beta=o(1)$. This proves \eqref{eq:free}.
\end{proof}

\section{The physical inverse on a shell}\label{sec:shell}
Fix a positive stop. We adapt the filled-region identities of \cite[Lemma 4.1]{CFKU} and \cite[(5.3)]{GA}. The singular part of the Maxwell inverse enters through the two-sided inverse, without any decomposition of a variable-coefficient kernel.

\subsection{Reproduction on the filled tube}
Write $A_x=L^\T_{1,\lambda,x}$, $B_y'=L_{2,\lambda,y}$. Choose a smooth $\theta=\theta_0(D/r(y))$ with $\theta_0=0$ through 2, $\theta_0=1$ from 3 and derivative compactly supported in $(2,3)$. On $D<R$, $y\in Y^\circ$, set
\[
 T_0=\theta G,\qquad F_0=A_xT_0,\qquad Q_0=B_y'T_0,
\]
filling the inner hole by zero. Both errors are commutators supported on $2r<D<3r$. In particular $F_0=\nabla_x\theta\times G$ columnwise. The second error applies $\nabla_y\theta\times$ to the transposed rows and then transposes back, including the derivative of $r(y)$. Extend only $F_0,Q_0$ by zero in $x$ across the outer face. Extending $T_0$ there could introduce a surface distribution.

\begin{lemma}\label{lem:repro}
On this filled tube and for every paired field we have
\begin{equation}\label{eq:repro}
 T_0=\cI_1^\T F_0,\qquad
 \lambda^{-1}\int F_0(x,y)^\T U_1(x)\,\dd x=U_2(y).
\end{equation}
\end{lemma}
\begin{proof}
Separate slots commute, so $B_y'F_0=A_x Q_0$ globally in the source variable by the common outer zero collar of the errors. There is no extension across the center boundary. In the tube, $A_x(T_0-\cI_1^\T F_0)=0$ since the correction output is remote. Also
\[
 B_y'(T_0-\cI_1^\T F_0)=Q_0-\cI_1^\T A_x Q_0=0
\]
by two-sided inversion on compact fields away from the correction. At the fixed positive stop the errors depend smoothly on $y$ with common compact source support locally in $y$, so differentiation of the inverse is justified by \eqref{eq:lift}. For known centers use the distribution $P_1(\cdot,y)$ obtained by testing smooth inverse outputs at $y$. By \eqref{eq:normal} we have globally in $x$
\begin{equation}\label{eq:delta}
 F_0=\lambda\delta_y I+A_x\big((\theta-1)P_1(\cdot,y)\big).
\end{equation}
The product in parentheses is compact in the chart. For any such distribution $Z_0$, $\cI_1^\T A_x Z_0=Z_0$ on local tests, by moving the derivative to the smooth inverse of the test and using its equation on the support. The first term of \eqref{eq:delta} contributes $P_1$ locally. Hence $\cI_1^\T F_0=\theta P_1$ on the known arm, including the zero core. The difference solves both equations in the whole filled tube. This tube is connected since its fibers contract to $y$ and $Y^\circ$ is connected. Open-set uniqueness for the sum gives the first identity.

Apply $B_y'$ to the second integral before division by $\lambda$. The result is
\[
 \int (A_xQ_0)^\T U_1=\int Q_0^\T L_{1,\lambda}U_1=0.
\]
At known centers \eqref{eq:delta} gives $\lambda U_1(y)=\lambda U_2(y)$. Indeed the compact distribution in parentheses pairs against $L_{1,\lambda} U_1=0$. One may first cut off the test outside a neighborhood of its support. Continue in $y$ alone. For $\theta P_1$ the same two identities, with $U_1(y)$ on the right, hold at every center directly by \eqref{eq:delta} for the unmixed error.
\end{proof}

This argument continues a difference after filling the hole. It never asserts that $G$ extends homogeneously through a pole. For instance take a constant-coefficient fundamental tensor with its pole displaced outside the closed test ball. Its columns are homogeneous solutions throughout the ball. Pairing the curl commutator with a direct plane wave gives zero, since we can replace $\theta$ by $\theta-1$ and integrate by parts with compact support. Evaluation of that wave at the displaced pole can be nonzero. Annular homogeneity alone would not give \eqref{eq:repro}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[deep!5] (0,.15) rectangle (14.1,1.02);
\fill[sea!16] (3.85,.15) rectangle (6.25,1.02);
\fill[rust!13] (9.15,.15) rectangle (11.6,1.02);
\draw[deep,->,thick] (0,.15)--(14.5,.15) node[right] {$D$};
\foreach \xx/\lab in {0/0,1.45/{r/2},2.75/{r},3.85/{2r},6.25/{3r},9.15/{z},11.6/{2z},14.1/{R}}{
\draw[deep] (\xx,.21)--(\xx,.05) node[below,text=black] {$\lab$};}
\draw[sea,thick,->] (1.45,1.43)--(14.1,1.43);
\draw[sea,thick] (1.45,1.32)--(1.45,1.54);
\node[above,sea] at (7.75,1.43) {continued tensor};
\draw[deep,dashed,thick] (2.75,.16)--(2.75,1.12);
\node[deep] at (1.36,.59) {filled core};
\node[sea] at (5.05,.59) {shell};
\node[rust] at (10.375,.59) {outer cutoff};
\node[deep] at (7.66,.59) {$\theta=1$};
\end{tikzpicture}
\caption{Separation at a fixed center, schematically. The sweep reaches $\ell=1/2$ and the dashed free face is $\ell=1$, at distances asymptotic to $r/2$ and $r$. The cutoff $\theta$ fills the core for reproduction. Only the outer cutoff and the center cutoff enter the free-face estimate.}
\label{fig:scale}
\end{figure}

\subsection{Cancellation of the inverse dilation}
Off the diagonal put $H_0=G-P_1$ and define
\begin{equation}\label{eq:shell}
 \begin{aligned}
 \mathcal A_y&=\{x\mid 2r<D(x,y)<3r\},\qquad
 M(y)=r^{-1}\|H_0(\cdot,y)\|_{L^2(\mathcal A_y)},\\
 \cR_y U&=\lambda^{-1}\int_{\mathcal A_y}
       (\nabla_x\theta\times H_0)^\T U\,\dd x .
 \end{aligned}
\end{equation}
Subtracting the paired identities gives $\cR_y U_1=U_2(y)-U_1(y)$. Subtracting the inverse identities and transposing gives
\begin{equation}\label{eq:far}
 H_0(x,y)^\T=\cR_y[P_1(x,\cdot)^\T],
                \qquad z/2<D(x,y)<3z .
\end{equation}
Indeed $\theta(x,y)=1$ in this range. Subtract the first identities in \eqref{eq:repro} for the two cutoffs and use the kernel $P_1/\lambda$ of $\cI_1^\T$ to obtain
\[
 H_0(x,y)=\lambda^{-1}\int_{\mathcal A_y} P_1(x,w)
       \big(\nabla_w\theta(w,y)\times H_0(w,y)\big)\,\dd w .
\]
After transposition the test at $w$ is $P_1(x,w)^\T=\lambda^3G_1(\lambda w,\lambda x)$, a \emph{direct} field in $w$ on a ball $B(y,C_0 r)$ containing the shell. Its pole is outside this ball since $r/z=o(1)$.

\begin{lemma}[Shell bound]\label{lem:shell}
For an $L^2$ solution of $L_{1,\lambda}U=0$ on the shell,
\begin{equation}\label{eq:cancel}
 |\cR_y U|\le C\|H_0\|_{L^2(\mathcal A_y)}\|U\|_{L^2(\mathcal A_y)}
 \le C r^{5/2} M(y)\sup_{\mathcal A_y}|U|.
\end{equation}
The same bound holds with $G$ replacing $H_0$ throughout.
\end{lemma}
\begin{proof}
This is a consequence of the standard Maxwell estimate and gradient decomposition, compare Bauer, Pauly and Schomburg \cite[Theorems 5.1 and 5.3]{BPS}. Use scaled $\gamma_1$ normal coordinates to pull the shell back to $2<|v|<3$. In flat $L^2$ project a one-form onto gradients of $H^1$ functions, a closed space by Poincar\'e's inequality. The remainder $e$ has zero divergence and zero normal trace on both spheres. Here $\|e\|_2\le C\|\dd e\|_2$. Indeed failure would give unit remainders with curls tending to zero. The curl-div estimate in Lemma~\ref{lem:fred} and compactness would yield a unit curl-free limit orthogonal to all gradients. This limit is smooth inside by its harmonic equation and is exact by simple connectivity. Its primitive belongs to $H^1$ modulo constants by Poincar\'e's inequality, for instance on nested concentric subshells with uniformly bounded Poincar\'e constants and a common interior mean. This contradicts orthogonality.

The charts after rescaling have uniformly bounded distortion. Pullback commutes with $\dd$, and two-forms scale by one additional power of $r$ relative to one-forms. Thus for $v=U$ or a column of $H_0$ solving the transpose equation we get, pooling channels,
\[
 v=\dd\phi_v+e_v,\qquad
 \|\dd\phi_v\|_2\le C\|v\|_2,\qquad
 \|e_v\|_2\le Cr\|\dd v\|_2\le C r\lambda\|v\|_2
\]
on $\mathcal A_y$. The column satisfies the transpose equation for the same material as the direct test. In each spatial pairing with column $h'$ the integrand is $\lambda^{-1}\dd\theta\wedge h'\wedge U$. The contribution with two gradients integrates to zero by Stokes since $\dd\theta$ vanishes near both ends, first for smooth primitives and then by $H^1$ approximation. What remains contains $e_{h'}\wedge U+\dd\phi_{h'}\wedge e_U$. Cauchy--Schwarz cancels the entire cost $(\lambda r)^{-1}$ from the inverse and the cutoff derivative. The shell volume is $O(r^3)$, proving \eqref{eq:cancel}. Only the transpose equation on the shell was used for $H_0$.
\end{proof}

For tests on the filled ball there is also a direct check by the classical path homotopy, compare \cite{CM}. For each channel set
$\phi(w)=\int_0^1(w-y)\cdot U(y+t(w-y))\,\dd t$. Differentiation and integration of $\partial_t(t U_i)$ give
\[
 (U-\nabla\phi)_i=\int_0^1 t(w-y)_j
       (\partial_jU_i-\partial_iU_j)(y+t(w-y))\,\dd t
\]
with summation in $j$. Thus $|\phi|\le Cr\sup|U|$ and $|U-\nabla\phi|\le C\lambda r\sup|U|$. For the gradient part integrate by parts using
$\Div(\nabla\theta\times h')=-\lambda\nabla\theta\cdot(N_1^\T h')$
channelwise. This gives the second bound in \eqref{eq:cancel} with the supremum on the ball.

For a column $U$ of the test in \eqref{eq:far}, subtract the paired combination $F_1(w)F_1(y)^{-1}U(y)$. By \eqref{eq:pole} and the frame bounds its residual is $O(rz^{-4})$ on the shell. The subtracted part has output bounded by $C J z^{-3}$ by reproduction and the exact frame fit \eqref{eq:fit}. Thus
\begin{equation}\label{eq:outer}
 |H_0(x,y)|\le C z^{-4}\big(J(y)+r^{7/2}M(y)\big),
                  \qquad z/2<D<3z .
\end{equation}
In particular the factor on $M$ has no continuation constant.

\subsection{The estimate before the metrics agree}
The first transpose lift kills $H_0$. In the center variable,
\[
 f_0=\cP_{2,y}H_0=(\cP_{1,y}-\cP_{2,y})P_1,\qquad
 |f_0|\le C J(y) D^{-5}
\]
by \eqref{eq:pole} and the smooth coefficient comparison. On $\mathcal O$ we have $D>2r/3$. At each center,
\begin{equation}\label{eq:forcing}
 \int_{\mathcal O_y} W|f_0|^2\,\dd x
 \le CJ^2 r^{-k}\int_{2r/3}^{4z} v^{k-8}\,\dd v
 \le CJ^2 r^{-7}\le Cr ,
\end{equation}
where $\mathcal O_y$ denotes the fiber and the volume factor is $O(v^2)\dd v$.

Choose $\xi$ smooth, one through 1 and zero from 2 onwards. Apply \eqref{eq:free} to
$V=\chi(y)\xi(D/z)H_0$. Its left side controls $\|\chi M\|_2^2$ since $\ell>1$ on the shell, $\xi=1$ there and $W,\beta$ are bounded below. The inner cutoff $\theta$ is absent. We account for all derivatives of the two remaining cutoffs.

\step{Center transitions}
At lower and lateral transitions $H_0$ and its derivatives vanish in open known-center neighborhoods. At the upper transition $t>t_0/2$, so $r\ge(t_0/2)^m$, $\beta\le Cm/t_0$. On the test domain $D>2r/3$. Proposition~\ref{prop:band} and \eqref{eq:pole} give total squared cost $C_m$, including products with derivatives of the outer cutoff.

\step{Outer transition}
On the enlarged annulus $\mathcal Z=\{y\in Y^\circ,\ z/2<D<3z\}$, derivatives of $D$ of orders one and two are $O(1)$ and $O(1/D)$. By \eqref{eq:small}, derivatives of $\log z$ cost $C\beta,C\beta^2$ and $z\beta=o(1)$. The corresponding derivatives of the cutoff therefore cost $C/z,C/z^2$. It remains to pay for
$\int_{z<D<2z} W\chi^2 z^{-2}|\partial H_0|^2$.

Take $\xi_1$ supported in $(1/2,3)$, one on $[1,2]$, and set $b_1=(z/r)^k z^{-2}$. On $\mathcal Z$ we have $W\asymp(z/r)^k$ and $|\partial\log b_1|\le C/z$. Test the unconjugated elliptic sum for $H_0$ by $\chi^2\xi_1(D/z)^2 b_1\overline{H_0}$ with coordinate measure. This is compactly supported in the band. Write the principal part in divergence form, with differentiated coefficients uniformly bounded. After taking real parts each differentiated cutoff in the gradient pairing costs a small fraction of the positive gradient integral and its own squared derivative times the other cutoff squared. The lower terms cost the same gradient fraction and $C b_1\chi^2\xi_1^2|H_0|^2$. The forcing product is bounded by $CW(|f_0|^2+\chi^2 z^{-4}|H_0|^2)$. Absorbing half the gradient integral thus bounds the remaining costs, including the pure second derivatives, by the integral of \eqref{eq:forcing} and
\[
 C\int_{\mathcal Z}(z/r)^k
       \big(\chi^2 z^{-4}+|\partial\chi|^2z^{-2}\big)|H_0|^2\,\dd x\,\dd y .
\]
Pay the second term by the center transition estimates first. In particular no division by $\chi$ and no unweighted $M^2$ are needed. In the first term insert \eqref{eq:outer} and use fiber volume $O(z^3)$. We obtain
\begin{equation}\label{eq:absorb}
 \|\chi M\|_2^2\le C_m+C\int_Y J^2r^{-7}\,\dd y
     +C\int_Y\chi^2 r^{-k}z^{k-9}\big(J^2+r^7 M^2\big)\,\dd y .
\end{equation}

\step{Absorption}
The loss in the last term is $k+(9-k)/18=103/36$. The two material terms are bounded by $C\int_Y(r+r^{8-103/36})\,\dd y$. The multiplier of $\chi^2 M^2$ is bounded by $C r^{149/36}$. Its constant uses only the local weights, lift bounds, \eqref{eq:pole}, the frames, \eqref{eq:free} and the shell estimate. For clarity, the coefficient of the last integral in \eqref{eq:absorb} comes from local estimates alone. Continuation was used quantitatively only for terms containing derivatives of $\chi$ on the high strip. Their contribution to $C_m$ is additive. Choose the even $m>13$ so large that $C\rho^{149m/36}<1/2$, along with the earlier local requirements. Then fix the range and decrease $\lambda$ as in Section~\ref{sec:stop}. At each positive stop the minimum of $r$ is positive and the shell norm is finite by compactness. Absorb there before any limit. We have proved
\begin{equation}\label{eq:M}
 \|\chi M\|_{L^2(Y)}\le C_m
   \qquad(0<\lambda<\lambda_m,\ s_\lambda>0).
\end{equation}

\section{What a first derivative can hide}\label{sec:jets}
We finish the proof of Proposition~\ref{prop:contact}. Suppose a sequence $\lambda\downarrow0$ has positive stops, and use the saturating centers in \eqref{eq:saturation}.

\subsection{From shell averages to Taylor coefficients}
For any uniformly smooth paired list, match the first-side first jet at $y$ by the sixteen fields of \eqref{eq:fit}. The coefficients are bounded, and are held constant in the shell variable. Values and $\cD$ match the full jet because the remaining components are determined by curl and divergence. The residual in the shell is $O(r^2)$ by Taylor expansion, so reproduction and \eqref{eq:cancel} give
\begin{equation}\label{eq:error}
 E_U=U_2-U_1-AU_1-P\cD U_1,\qquad
 |E_U(y)|\le C_U r^{9/2} M(y).
\end{equation}
Append fourteen paired columns with zero value and first derivative at zero, spanning the free second derivatives. Divide them by $\lambda^2$ after dilation. The two sides have identical contact jets by smoothness from the known ball. Taylor expansion gives uniform bounds through every fixed order. The thirty columns tend to a basis of pairs of gradients of harmonic polynomials of degrees $1,2,3$. At every bounded center translation gives a triangular jet matrix with invertible diagonal. Use Euclidean symmetric trace-free projections on each graded piece, which remain jet coordinates for small dilation by continuity of the constraints. Thus the thirty-column matrices in these coordinates have uniformly bounded inverses.

On the ball of radius $c w_*$ about $y_*$ we have $\chi=1$ and $r\le C_m w_*^m$ by the Lipschitz bound on $w_s$. Use a smooth compact kernel in the unit ball of integral one annihilating every monomial of positive degree through $4m$. To construct it multiply a positive interior bump by a polynomial, solving the moment equations with its positive definite polynomial Gram matrix. Average $\partial^\alpha E_U$ against this kernel rescaled to the small ball. Moving the derivatives to the normalized kernel costs $C_m w_*^{-|\alpha|-3/2}$ in $L^2$. The Taylor error uses absolute bounds through order $4m+6$ for $E_U$, available from the fields and smooth fit. Hence \eqref{eq:M} and \eqref{eq:error} imply
\begin{equation}\label{eq:moment}
 |j^5 E_U(y_*)|
 \le C_m\big(w_*^{(9/2)m-5-3/2}+w_*^{4m+1}\big)=o(d_*) .
\end{equation}
The exponent margin is $m/2-13/2>0$. We have differentiated only the smooth expression for $E_U$, without differentiating the pointwise choice of matching coefficients. The estimate is uniform on bounded combinations of the thirty columns with coefficients held fixed under differentiation.

Every derivative below the top order tracked in \eqref{eq:jetnorm} is $o(d_*)$ at $y_*$. It vanishes on $\psi=0$, including at zero by flatness. Integrate its next derivatives on the normal segment from that surface. Decreasing $\beta$ gives
\[
 r_s(\psi-t_0)^4\le d_* e^{-4\beta_*(\psi_*-\psi)}\qquad(0\le\psi\le\psi_*),
\]
so the bound is $C d_*/(4\beta_*)$, with $\beta_*\to\infty$ since $s_\lambda+w_*\to0$.

Extract subsequential limits of the homogeneous Taylor terms at $y_*$ of orders $3,4,3$ of $A,P,\Delta N$, respectively, divided by $d_*$. Write $A_3,P_4,N_3$ for these polynomials in a formal variable $v$. At least one is nonzero by saturation and the lower derivative estimates. With $N_0=B(0)\otimes I_3$ from the original contact chart,
\begin{equation}\label{eq:split}
 L_3=N_0^{-1}N_3=I_2\otimes C_3+D_3\otimes I_3 ,
 \qquad C_3\text{ real symmetric},\quad D_3\text{ complex}.
\end{equation}
Indeed, write $\Delta C=C_2-C_1$ and $\Delta B=B_2-B_1$. The factors are smooth functions of $N$, so their lower differences are negligible. In
$\Delta N=B_1\otimes\Delta C+\Delta B\otimes C_2$
only terms placing all three derivatives on a difference survive. Thus $C_3$ is the normalized limiting cubic of $\Delta C$ and $B(0)D_3$ that of $\Delta B$, with $(B(0)D_3)_{12}=0$.

\subsection{The equations seen by the physical jets}
Take a homogeneous pair $U$ of harmonic gradients of vector degree $i=0,1,2$. Select bounded combinations of the thirty paired columns whose first-side terms of degrees below $i$ vanish \emph{exactly} at $y_*$ and whose degree $i$ term tends to $U$. The uniformly invertible graded coordinates allow this prescription. With all lower derivatives zero the dependent slots are precisely the symmetry and current-metric trace constraints, tending to their Euclidean limits.

Put $W'=U_2-U_1$ for these combinations. Its terms below degree $3+i$ are $o(d_*)$, and its term of degree $3+i$ divided by $d_*$ tends to
\[
 W_U=A_3 U+P_4\,\partial U .
\]
Indeed a degree above three on $A$ or above four on $P$ multiplies a term from an input degree below $i$, which vanishes. The same argument applies to $\Delta N\,U_1$. When $i=0$ the displayed derivative term is absent. The highest order needed on the error is five, covered by \eqref{eq:moment}. No estimate of the untracked high derivatives relative to $d_*$ is being assumed.

In the two exact difference equations
\[
 \curl W'=\lambda(N_2 W'+\Delta N\,U_1),\qquad
 \Div(N_2 W'+\Delta N\,U_1)=0 ,
\]
take degree $2+i$, divide by $d_*$ and pass to the limit. The curl right side vanishes. Multiply the divergence channels by $B(0)^{-1}$. By linearity, for all pairs of harmonic gradients of vector degree at most two,
\begin{equation}\label{eq:test}
 \curl W_U=0,\qquad \Div(W_U+L_3U)=0 .
\end{equation}
In particular the second test uses the physical divergence constraint before passage to the limit.

\subsection{Classification and the coordinate condition}
Fix one output-input block, denoting its three polynomials by $A,P,L$. Thus $L$ is symmetric in space. At each point we may independently vary the gradient, trace-free Hessian and symmetric trace-free third derivative of a harmonic polynomial $u$ of degree at most three, by translating homogeneous harmonic polynomials. Taking a null cube as third derivative in the curl test on $U=\nabla u$ gives
\[
 \zeta\times P(\zeta\zeta^\T)=0\qquad (\zeta\cdot\zeta=0).
\]
Set $\zeta=(s^2-t^2,i(s^2+t^2),2st)$. Its components have no common nonconstant polynomial factor. The quartic vector $P(\zeta\zeta^\T)$ must be a rational multiple of $\zeta$, and the reduced denominator divides all three components. Thus the multiplier is a binary quadratic, of the form $\zeta\cdot V$ since the components span the binary quadratics. The null squares span the trace-free symmetric space. Indeed products of the three components span all five binary quartics in the monomial basis, leaving just the trace relation on six symmetric entries. Hence
\[
 P(S')=S'V\quad\text{for every symmetric trace-free }S'.
\]
The vector $V$ depends linearly on the entries of $P$ and is homogeneous quartic in $v$.

Writing $(DV)_{ij}=\partial_j V_i$, the field comparison becomes
\[
 W_U=\nabla(V\cdot\nabla u)+\big(A-(DV)^\T\big)\nabla u .
\]
Testing curl against Hessians forces $(A-(DV)^\T)S'$ symmetric for every such $S'$. Diagonal trace-free tests kill off-diagonal entries of the first factor, then symmetric off-diagonal tests equate its diagonal entries. Constant gradient tests force the scalar to be constant in space, hence zero by cubic homogeneity. Next divergence on Hessians and gradients gives
\[
 (DV+(DV)^\T+L)_{\tf}=0,\qquad \Delta V+\Div_{\rm col} L=0 ,
\]
where the divergence is taken on each column. Indeed $\Delta(V\cdot\nabla u)$ pairs $\Delta V$ with the gradient and $2DV$ with the Hessian. Writing $L=fI-DV-(DV)^\T$ in the second equation yields $\nabla(f-\Div V)=0$. Homogeneity proves
\begin{equation}\label{eq:pullback}
 A=(DV)^\T,\qquad P(S')=S'V,\qquad
 L=(\Div V)I-DV-(DV)^\T .
\end{equation}
These formulas give exactly the linear terms of pullback of a one-form and the identity contravariant density under $v\mapsto v+\tau V(v)$, as can be checked from Example~\ref{ex:shear}.

There is initially a vector for each block. By \eqref{eq:split} the off-diagonal channel vectors, the diagonal difference and the imaginary parts of both diagonal vectors have zero trace-free symmetric gradient. This is the conformal Killing reduction used for matrix displacement in \cite[\S6]{connection} and \cite[\S6]{Goel}. Explicitly, for any such vector $T'$ and $\vartheta=\Div T'/3$, differentiating and permuting indices gives
\[
 \partial_i\partial_j T'_k=\delta_{jk}\partial_i\vartheta+
                  \delta_{ik}\partial_j\vartheta-\delta_{ij}\partial_k\vartheta.
\]
Taking divergence in $k$ gives $\partial_i\partial_j\vartheta=-\delta_{ij}\Delta\vartheta$. The trace gives zero Hessian, so all third derivatives of $T'$ vanish. Quartic homogeneity forces $T'=0$. A single common real diagonal vector $V$ remains.

To remove it use the exact fit on the frame and marker. In the scaled chart $Z$ denotes the column already divided by $\lambda$, so \eqref{eq:marker} returns the scaled coordinates. Set $q=F_1^{-1}Z_1$. Subtract the fit for $F$ times $q$ from that for $Z$ \emph{before} differentiating. The value coefficient cancels identically and
\begin{equation}\label{eq:anchor}
 F_2^{-1}Z_2-q=F_2^{-1}P\big(\cD Z_1-(\cD F_1)q\big).
\end{equation}
Here $\cD$ acts columnwise on $F_1$. The first three real parts on the left are identically zero. Take the quartic homogeneous part at $y_*$ divided by $d_*$. The lower jets of $P$ disappear, $F_2\to I$, $\cD F_1\to0$ and $\cD Z_1\to(S,0)$. Thus $SV=0$. Since $S$ is invertible, all vectors vanish. Equation~\eqref{eq:pullback} gives $A_3=P_4=N_3=0$, contradicting saturation. Positive stops along a sequence tending to zero are impossible. A zero stop proves Proposition~\ref{prop:contact}, and Section~\ref{sec:global} completes Theorem~\ref{th:main}.\hfill$\square$

\step{Slack in the powers}
For $z=r^\alpha$ the loss in \eqref{eq:absorb} is $k+\alpha(9-k)$, less than seven for $0<\alpha<9/13$. For a stopping power $p$ in place of four, \eqref{eq:forcing} stays bounded when $p\ge7/2$. In the geometry and in the bulk comparison replace $r^4$ by $r^p$ throughout. The connection error is $O(r^{p+1}(1+\beta))$ and the largest relative bulk error is $O(r^p/\eta^2)=O(r^{p-2}/\beta)$ on $\ell\ge1$. Both comparisons still have a strict margin. The first-jet fit works when $p<9/2$ and $m(9/2-p)>13/2$, using moments through $\lceil pm\rceil$. A value fit alone with $r^{7/2}M$ has no strict margin at $p=7/2$ in this argument. These are sufficient conditions on this proof's choices.

\section{A shorter Euclidean proof}\label{sec:short}
We give a second proof of Corollary~\ref{cor:euclidean}, avoiding the comparison of different principal metrics and the quartic test. This uses the fixed-geometry strategy of \cite[\S5]{GA} with the curl cancellation.

In shared physical coordinates write $N_j=(\mu_j B_j)\otimes C_{\rm Eucl}$, with $C_{\rm Eucl}$ the Euclidean metric density in the chosen chart. Use common Euclidean normal collars in Proposition~\ref{prop:jets}. The spatial factors of the layers agree. At order zero one obtains equality of $\mu B$, and at each further order the only term after the common positive moment is $2|\xi|^2$ times the first possible derivative difference of $\mu B$ in orthonormal tangential coordinates. Its entry $12$ recovers $\mu$. Thus attach a common cap in physical coordinates, keeping $\mu>0$ and the channel matrix invertible. This auxiliary extension requires no sign condition on $\sigma$ outside the physical bodies. Use the normalized formulation of Section~\ref{sec:boundary} for the two inverses. In Cartesian coordinates multiply the respective lifts by $\mu_j^2$ to give both the Euclidean principal part with uniformly smooth lower coefficients.

Work on the component of interior agreement reached from the cap outside $K$. On it all paired fields and both kernel arms agree as before. At a touching ball use the same Cartesian chart on both sides with a common rigid motion. Take a frame $F_j$ of six fields invertible at contact, large $m$ and then fixed small dilation. In Sections~\ref{sec:band}--\ref{sec:free} take both auxiliary metrics $\gamma_j=e^{-2\eps x_3}I$ from the common principal part of the rescaled lifts. Thus \eqref{eq:disc} holds with zero discrepancy for every $s>0$. The two original first-order equations, their true inverses and the shell functional still use their respective materials. All sweeps can start from the same fixed-separation construction. Apply \eqref{eq:free} to the cutoff of $G$ itself. Write $M_G$ for \eqref{eq:shell} with $G$ in place of $H_0$. By the unsubtracted \eqref{eq:repro} the outer kernel test is again $P_1(x,\cdot)^\T$, and the value-matched part now has output $F_2(y)F_1(y)^{-1}U(y)$ of size $O(z^{-3})$. Lemma~\ref{lem:shell} yields
\[
 |G|\le C z^{-4}(1+r^{7/2}M_G),\qquad z/2<D<3z .
\]
Use a lower height transition $-0.1t_0\le\psi\le-0.05t_0$, with lateral and upper transitions as before. Put $r_-=r_s(-1.1t_0)$ using the argument $t=\psi-t_0$. The center derivatives on the known lower and lateral strips use $G=P_1$. Their squared cost per center is bounded by
\[
 C r^{-k}\int_{2r/3}^{4z}v^{k-6}\,\dd v\le C r^{-5}\le C r_-^{-5}
\]
on the cutoff support by \eqref{eq:pole}, including simultaneous cutoff derivatives since $z^{-1}\lesssim D^{-1}$ on their support. The enlarged-annulus term with $|\partial\chi|^2$ has this same bound there. The high strip costs $C_m$. There is no forcing. Repeating the energy estimate gives
\[
 \|\chi M_G\|_2^2\le C_m(1+r_-^{-5})
       +C\int_Y\chi^2r^{-103/36}(1+r^7M_G^2)\,\dd y .
\]
As $103/36<5$, absorption gives $\|\chi M_G\|_2^2\le C_m(1+r_-^{-5})$ uniformly in $s$.

For any paired field the value-matched residual $U_2-F_2F_1^{-1}U_1$ is independent of $s$ and bounded by $C_U r^{7/2}M_G$ by \eqref{eq:repro} and \eqref{eq:cancel}. On a fixed neighborhood with $\chi=1$, $\psi<0.1t_0$, its squared integral tends to zero, since for $a>0$
\[
 r_s(-a)\sim s^m e^{-ma/s},\qquad
 r_s(-0.9t_0)^7(1+r_s(-1.1t_0)^{-5})\longrightarrow0
\]
by $7(0.9)-5(1.1)=0.8$. Hence all paired fields satisfy the value relation there. This passage uses no consistency between separate choices of extension at infinitely many $s$.

Curl on zero-value free first jets forces each spatial block of $F_2F_1^{-1}$ to multiply every trace-free symmetric matrix to a symmetric matrix. The diagonal and off-diagonal tests above give $F_2F_1^{-1}=T_c\otimes I_3$. On arbitrary values the spatial blocks $[\nabla(T_c)_{ij}]_\times$ of the derivative action, where $[v]_\times u=v\times u$, equal the corresponding blocks of
$\lambda(N_2(T_c\otimes I_3)-(T_c\otimes I_3)N_1)$. A skew matrix that is also scalar must vanish. Thus $T_c$ is constant, identity on the known side, and $N_1=N_2$. This removes any interior frontier in the common component. If the two enlarged interiors differed, a path in one from the cap to the difference would first meet the boundary of the other inside it. Six independent values there contradict the zero electric tangential trace on that boundary. Fill $K$ and remove the common cap to conclude.

\section{Instability and the number of readings}\label{sec:instability}
The uniqueness proof uses exact agreement on an open region. It provides no error estimate from a distance between data sets. In particular the input domains and the vertical spaces can vary through resonance. We now work in a uniformly coercive class where the data have a fixed norm.

For exponential instability see Mandache \cite{Mandache}, the complex angular example in Isaev \cite[Theorem 2.4]{Isaev} and the general mechanisms in \cite{KRS}. Caro \cite[Corollary 1]{Caro} obtains conditional stability for local Maxwell data with a partially flat or spherical boundary and coefficient assumptions. The next argument follows the mechanism of Diao, Durdiev and Fei \cite[\S10.2, Lemma 10.1 and (10.5)--(10.6)]{DDF}. They exchange opposite real Lam\'e perturbations by rotation and use the resulting selection rule, interior decay and a zero-trace correction for a vector boundary map. We apply this construction to the Maxwell trace quotient, estimate a whole high angular subspace by nested balls, and test persistence under coordinate changes. For the azimuthal selection rule and rotation phase of the electromagnetic scattering matrix see also \cite[\S3.3]{optical}.

\subsection{A sign pair in a dissipative ball}
Let $\Omega$ be the unit ball, $\omega=\mu=\sigma=1$ and $q_0=1+i$. In cylindrical coordinates $(\rho,\varphi,x_3)$ choose a smooth axisymmetric $0\le b_*\le1$ supported away from the axis inside $|x|<1/2$, equal to one near a point $p$ of angle zero. For integers $n\ge1$ put
\begin{equation}\label{eq:signs}
 q_\pm=1+i\ \pm a_n b_*\cos(n\varphi),\qquad 0<a_n\le1/4 .
\end{equation}
Thus $q_\pm=\epsilon_\pm+i$, and only the real permittivity changes. Use the complex trace Hilbert space
\[
 \cT=H(\curl,\Omega)/H_0(\curl,\Omega)
\]
with quotient norm, where $H(\curl)=H(\dd)$ in Euclidean components. For a patch use the closure of its smooth compactly supported tangential traces with the full zero-extension norm. We use the anti-dual in the second slot. Define
\begin{equation}\label{eq:admit}
 \begin{aligned}
 A_q(E,V)&=\int_\Omega\big(\curl E\cdot\overline{\curl V}
                               -q E\cdot\bar V\big)\,\dd x,\\
 \langle\Lambda_q f,g'\rangle&=A_q(E_q(f),V_{g'}) .
 \end{aligned}
\end{equation}
Here $E_q(f)$ solves the electric equation with trace $f$, tested against all zero-trace fields, and $V_{g'}$ is any lift. In fact $H=\curl E$, $\curl H=q E$, and Stokes gives the pairing $\int_{\partial\Omega}\overline{\trc V_{g'}}\wedge\trc H$ for smooth fields. Thus restricting both slots gives exactly the measured magnetic response on smooth patch inputs.

\begin{theorem}\label{th:instability}
For \eqref{eq:signs} there are constants $c,C>0$ independent of $n,a_n$ such that
\begin{equation}\label{eq:exp}
 \|\Lambda_{q_+}-\Lambda_{q_-}\|_{\cT\to\cT^*}
 \le C a_n e^{-cn},\qquad
 \|\epsilon_+-\epsilon_-\|_\infty=2a_n .
\end{equation}
The upper bound also holds with both slots restricted to any patch. Fix a nonempty relatively open spherical patch $\Gamma$. For $B_\pm$ in \eqref{eq:system} with $a=b=0$ and $c=q_\pm$, define the discrepancy $D_\Gamma(n)$ below. Then for large $n$ we have
\begin{equation}\label{eq:quot}
 \begin{aligned}
 D_\Gamma(n)&=\inf_{\Phi|_\Gamma=\id}
 \big(\|\Phi^*I-I\|_\infty+\|B_+-B_-\circ\Phi\|_\infty\big),\\
 \min(a_n,c_\Gamma/n)&\le D_\Gamma(n)\le \min(2a_n,C/n).
 \end{aligned}
\end{equation}
The infimum uses smooth orientation-preserving diffeomorphisms of the closed ball, with Euclidean matrix operator norms.
\end{theorem}
\begin{proof}
For $q=q_0,q_+,q_-$,
\[
 \Rea\big((1+2i) A_q(E,E)\big)
  =\|\curl E\|_2^2+\int_\Omega (2-\Rea q)|E|^2\,\dd x
  \ge\|\curl E\|_2^2+\tfrac34\|E\|_2^2 .
\]
The conjugate coefficients use $1-2i$. Taking a lift of controlled quotient norm and solving on the zero-trace space by coercivity gives uniform direct and adjoint solution bounds in $H(\curl)$. The second slot of \eqref{eq:admit} is independent of the lift. Use $E_{\bar q_-}(g')$ there and subtract, removing the zero-trace difference of the two direct fields in $A_{q_-}$ by the adjoint equation. This gives
\begin{equation}\label{eq:pairing}
 \langle(\Lambda_{q_+}-\Lambda_{q_-})f,g'\rangle
 =-\int_\Omega(q_+-q_-)\, E_{q_+}(f)\cdot\overline{E_{\bar q_-}(g')}\,\dd x .
\end{equation}

\step{Exact selection}
Rotations about the third axis act by one-form pullback, unitarily and strongly continuously on $\cT$ by the same properties on the graph space. At angle $\pi/n$ they exchange the two coefficients. By covariance the difference pairing changes sign under simultaneous rotation of the traces. The orthogonal character projections are obtained by averaging against $e^{-ij\theta}$ on the circle, with dense finite sums by Fourier approximation. On characters $j,k$ a nonzero pairing requires $e^{i(j-k)\pi/n}=-1$, so $j-k$ is an odd multiple of $n$. Both $|j|,|k|<n/2$ are impossible. This cancels the entire low-low block for the nonlinear dependence on the coefficient. The argument uses the two media together.

\step{High angular inputs}
The constant-background solution commutes with rotation. For a trace in the sum of the high spaces $|j|\ge n/2$, its Cartesian scalar components have angular orders of magnitude at least $n/2-1$, since the vector action contributes only $0,\pm1$. The constant equation gives $\Div E=0$ and $(-\Delta-q_0)E=0$. On concentric balls $1/2\le r<R\le3/4$,
\[
 (n/2-1)\|E\|_{L^2(B_r)}
 \le \|\partial_\varphi E\|_{L^2(B_r)}
 \le \|\nabla E\|_{L^2(B_r)}
 \le C(1+(R-r)^{-1})\|E\|_{L^2(B_R)}.
\]
Use angular orthogonality and $\rho\le1$. The last inequality follows by testing the scalar equations with a squared radial cutoff times the conjugate component, using $|\nabla\chi|\le C/(R-r)$ and absorbing half the gradient term. Take steps $R-r=D_0/n$ with $D_0$ sufficiently large and fixed. For large $n$ the norm contracts by at least a factor of two at each of $\lfloor n/(4D_0)\rfloor$ steps. The uniform solution bound gives
\[
 \|E_{q_0}(f)\|_{L^2(B_{1/2})}\le C e^{-cn}\|f\|_\cT
\]
on the full high subspace. The same holds for the conjugate background.

For $q=q_\pm$ the zero-trace difference from the background has variational source $(q-q_0)E_{q_0}(f)$. Hence its global graph norm is bounded by $Ca_n\|E_{q_0}(f)\|_{L^2(B_{1/2})}$. This transfers the interior exponential estimate to the perturbed fields and likewise to their adjoints, without assuming angular separation for the perturbed equations. Split both traces into low and high parts. The low-low block vanishes and each remaining term of \eqref{eq:pairing} has a high factor. This proves \eqref{eq:exp} after increasing the constant for finitely many $n$. The contrast attains $2a_n$ at $p$. Restrict the full pairing only now, so that the patch need have no rotational symmetry.

\step{Fixing the patch}
If $\delta=\|\Phi^*I-I\|_\infty$ is small, lengths are distorted by factors between $\sqrt{1-\delta}$ and $\sqrt{1+\delta}$. Taking infima of lengths in both directions changes intrinsic distances by $O(\delta)$ on the ball. They equal Euclidean distances by convexity. Fix four affinely independent points $p_0,\ldots,p_3$ of the open spherical patch. Differencing squared distances to $p_i$ and $p_0$ bounds
$|(p_i-p_0)\cdot(\Phi(p)-p)|\le C\delta$, so $|\Phi(p)-p|\le C_\Gamma\delta$. If $\delta<c_\Gamma/n$ for a sufficiently small constant, then $\cos(n\varphi(\Phi(p)))>0$ since $p$ is away from the axis. The two $21$ entries at $p$ and $\Phi(p)$ differ by at least $a_n$. Otherwise the first norm already costs $c_\Gamma/n$.

\step{A rotation fixing the whole boundary}
For the upper bound the identity costs $2a_n$. Alternatively, choose a smooth radial cutoff $\chi_0$ equal to one for $r\le1/2$ and zero for $r\ge3/4$. With $R_\theta$ the rotation about the third axis use
\[
 \Phi(x)=R_{\pi\chi_0(|x|)/n}\,x .
\]
The radius is unchanged, so negating the angle gives the inverse. Varying the angle continuously from zero gives orientation preservation. On the support of $b_*$ the rotation reverses the sign of $\cos(n\varphi)$, and the amplitude is invariant everywhere. Thus $B_-\circ\Phi=B_+$. Differentiating the angle contributes a matrix of norm at most $\pi\|\chi_0'\|_\infty/n$ to the orthogonal part of the derivative, giving $\|\Phi^*I-I\|_\infty\le C/n$. This proves \eqref{eq:quot}.
\end{proof}

\subsection{Consequences for moduli}
Let $d_n$ be the full or restricted norm discrepancy. It is positive by Corollary~\ref{cor:euclidean} and \eqref{eq:admit}. Three choices illustrate the role of a priori bounds.
\begin{enumerate}
\item Fixed $a_n=1/4$ excludes a uniform modulus for scalar sup-norm recovery in physical coordinates under only the pointwise bounds in this family.
\item For integer $l\ge1$, $a_n=n^{-l}/4$ gives uniformly bounded $C^l$ families since derivatives of order $j$ of the oscillatory bump cost $O_j(n^j)$. A uniform error modulus $o(|\log d|^{-l})$ is impossible, since $|\log d_n|\ge c'n$ for large $n$.
\item For $a_n=e^{-\sqrt n}/4$ both sequences converge to the background in $C^\infty$. Even on the compact family consisting of these sequences and the limit, every positive H\"older exponent fails, since $a_n/d_n^\alpha\to\infty$ for each $\alpha>0$.
\end{enumerate}
The last two obstructions hold also for $D_\Gamma(n)$, since its lower bound then dominates a fixed positive multiple of $a_n$. With fixed amplitude, however, \eqref{eq:quot} gives $D_\Gamma(n)\asymp_\Gamma n^{-1}$, tending to zero. This pair therefore rules out an $o(|\log d|^{-1})$ modulus for this discrepancy under just the pointwise bounds, while leaving open the existence of a modulus. The upper bound in \eqref{eq:quot} estimates only the discrepancy of the displayed pairs. No upper stability rate on a class follows. On any separately specified compact parameter quotient with a continuous injective forward map into a Hausdorff data space the inverse on its image is continuous by compactness, uniformly so for compatible metrics. In the present fixed-ball coercive example continuity follows directly by the same difference identity as \eqref{eq:pairing}.

\subsection{A nonzero illumination and finite scalar data}
Even one nonzero full-boundary illumination can fail. On the same ball use $\omega=\mu=1$ and
\[
 E=f(r)(-x_2,x_1,0),\qquad H=\curl E,\qquad r=|x| .
\]
The field is divergence free, and applying the scalar Laplacian to each component gives $\curl\curl E=-(f''+4f'/r)(-x_2,x_1,0)$. Start with
\[
 f_0=e^{-\alpha r^2},\qquad \alpha=(1+i)/10,\qquad
 q_0^{\rm rad}=10\alpha-4\alpha^2 r^2=1+i(1-0.08r^2).
\]
For a nonzero smooth real bump $b_0$ supported in an interior annulus put $f_s=f_0e^{s b_0(r)}$ and $q_s^{\rm rad}=-(f_s''+4f_s'/r)/f_s$. These are smooth at zero by agreement with the original pair. For sufficiently small real $s$, both parts of the coefficient stay positive and $2\Ima q_s^{\rm rad}-\Rea q_s^{\rm rad}>0$, preserving coercivity. The coefficient changes for $s\ne0$ by uniqueness for the radial equation from the collar. Both traces stay identical there, with nonzero electric trace. This is one failing prescribed input on $\Gamma=\partial\Omega$.

More generally $N$ continuous real scalar readings cannot be injective on the unrestricted class. Vary $N+1$ independent small real interior bumps in the coercive ball, giving an open parameter ball in $\R^{N+1}$. An injection into $\R^N$, followed by inclusion as a hyperplane, contradicts invariance of domain. Complex scalar readings count as two real readings. A finite number of spatially resolved output fields is still infinite-dimensional, and these examples leave open what a suitably chosen finite family of such illuminations can achieve.

\pdfbookmark[1]{Contributions and verification}{disclosure}
\section*{Contributions and verification}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\clearpage
\pdfbookmark[1]{References}{bibliography}

\end{document}